\documentclass[12pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=5.65in,textheight=8.35in,centering]{geometry}
\usepackage[hidelinks,pdfdisplaydoctitle]{hyperref}
\hypersetup{pdftitle={Exact minimum orders for alternating quotients of graph automorphism groups},pdfauthor={},pdfsubject={Finite permutation groups and graph automorphisms},pdfcreator={}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Stab}{Stab}
\newcommand{\BB}{B_n}
\newcommand{\Aff}[1]{A(#1)}
\newcommand{\Gs}{G^\star}
\newcommand{\Ks}{K^\star}
\newcommand{\OO}{\mathcal O}
\newcommand{\PP}{\mathcal P}
\newcommand{\JJ}{\mathcal J}
\newcommand{\XX}{\mathcal X}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\od}{\mathrm{odd}}
\title{\Large\bfseries Exact minimum orders for alternating\\
quotients of graph automorphism groups}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $m(n)$ be the fewest vertices of a finite simple graph whose
full automorphism group maps onto $A_n$. Write
$B_n=\binom n{\lfloor n/2\rfloor}$. For all sufficiently large $n$,
we prove that $m(n)=4B_n$ if $n\equiv3\pmod4$ and $m(n)=2B_n$
otherwise. For directed graphs the answer is always $2B_n$, even
if one allows arbitrary unary and binary relations in the minimization.
The constructions have full group $A_n\times C_2$. Every graph minimizer has this full group, and we classify its
possible permutation actions.
Requiring the kernel to have odd order raises the minimum to
$\Theta(2^n)$ in both problems. The lower bounds combine consistency
on small sets of letters with independent corrections on distinct
large sets. The latter independence follows by converting a common
quotient into a locally split central extension. For $n\equiv2\pmod4$
one extremal graph uses four cyclically arranged vertices
over each unordered division into halves.
\end{abstract}

\tableofcontents

\section{The two minima}\label{sec:main}

A finite group may admit a faithful action on very few points even
though a graph with precisely that permutation group requires many
more. This distinction is particularly sharp for alternating groups.
On its natural set $A_n$ has the same orbits on ordered pairs as $S_n$
for $n\ge4$. Thus no collection of binary relations on those letters
can distinguish the two groups. How many points does it take to
distinguish them if the alternating group need only occur as a
quotient, and its letters need not be points of the structure?

\subsection{Results}

Fix a set $L$ of $n$ letters. Write $A=\Alt(L)$, $s=\lfloor n/2\rfloor$
and $\BB=\binom ns$. We use two classes of finite structures.
\begin{itemize}
\item A graph is simple and undirected, without vertex colours.
Its order is the number of vertices.
\item A binary structure on $\Omega$ consists of named subsets of
$\Omega$ and of $\Omega^2$. Each relation is preserved individually.
We allow arbitrary families of relations, including directed relations
and relations meeting the diagonal.
\end{itemize}
Write $m(n)$ and $b(n)$ for the least orders of a graph and a binary
structure, respectively, admitting an epimorphism
\[
                 \pi:\Aut(\XX)\longrightarrow A .
\]
Throughout, degree refers to the number $n$ of letters unless a
vertex degree or permutation degree is explicitly specified. The
action on $\Omega$ is the full automorphism action of $\XX$.
No section of $\pi$ is assumed. We write $m_{\od}(n)$ and $b_{\od}(n)$
for the corresponding minima subject to $|\ker\pi|$ being odd.
The trivial group has odd order in this convention.

\begin{theorem}\label{th:main}
For all sufficiently large $n$,
\[
 b(n)=2\BB,\qquad
 m(n)=
 \begin{cases}
  4\BB & n\equiv3\pmod4,\\
  2\BB & n\equiv0,1,2\pmod4.
 \end{cases}
\]
A single irreflexive directed relation suffices to attain $b(n)$,
with opposite arcs allowed. Both minima are attained with full
automorphism group $A\times C_2$ and quotient the first projection.
\end{theorem}

The distinction in the exceptional residue class concerns the ability
to distinguish the two orders of a pair. For instance, a graph with any
number of vertex and edge colours still falls under the larger lower
bound in that class. We prove this stronger assertion below.

\begin{theorem}\label{th:odd}
For all sufficiently large $n$,
\[
  2^{n-2}\ \le\ b_{\od}(n)\ \le\ m_{\od}(n)
               \ \le\ 2^{n+1}+O(n^2).
\]
The graphs in the upper bound have full automorphism group $A$.
\end{theorem}

By Stirling's formula,
\[
             \BB\sim \sqrt{\frac{2}{\pi n}}\,2^n .
\]
Consequently a central kernel of order two realizes the entire
improvement in order of magnitude over odd kernels, even when odd
kernels of unbounded order are allowed. The ratio $m(n)/b(n)$ has
two distinct subsequential limits, $1$ and $2$.

An orientation of a set of size at least two is an ordering modulo
even permutations. We call the set of both orientations of all
$s$-subsets of $L$ an \emph{oriented layer}. The following refinement
concerns the permutation representation itself.

\begin{theorem}\label{th:eq}
Suppose that $n$ is sufficiently large and odd.
At equality in the binary minimum the action of the full group, with
its specified quotient, is the natural action of $A\times C_2$ on
one oriented layer. At equality in the graph minimum it is the same
action on one layer for $n\equiv1\pmod4$ and on two disjoint copies
for $n\equiv3\pmod4$. In each case $C_2$ acts by simultaneous
orientation reversal.
\end{theorem}

The even-degree graph cases are treated in
Theorems~\ref{th:evenrigid} and~\ref{th:split}. In degree
$2$ modulo four the action is again on one oriented layer. In
degree zero modulo four there is one further action on two orbits,
distinguished by the two possible signs in the identification of
complementary orientations. In particular the order-two kernel
is forced at the graph minimum in all four residue classes.

These statements determine the actions up to a relabelling of the
points. There can be many choices of relations with the given action.
For example, passing to the complement preserves a graph's full
automorphism group and its action.

\subsection{Earlier bounds and the questions they leave}

Frucht \cite{Frucht} showed that every finite group occurs as the
full automorphism group of a finite graph. For a
recent account of minimum orders in that problem see Deligeorgaki
\cite{Del}. In the case of $A_n$, Liebeck \cite{Lie} proved a lower
bound $2^n-n-2$ for $n\ge13$, sharp for $n\equiv0,1\pmod4$,
as recorded by Babai \cite[p.~33]{Bab}. Babai's Conjecture 16.2 there
asks for a lower bound $c^n$, $c>1$, when one only prescribes the
quotient. The distinction from faithful permutation representations
of abstract extensions is essential. Guralnick and Liebeck
\cite{GL} exhibit nonsplit extensions with alternating quotient in
permutation degree of quadratic order.

Ganz \cite[Theorem 1.1]{G} answered Babai's question by proving, for
$n\ge20$,
\[
            \BB\le m(n)\le n+4\BB ,
\]
with upper bound $n+2\BB$ for $n\equiv0,1\pmod4$. The questions at
the end of \cite{G} ask for the leading constants, possibly depending
on the residue class, and for the effect of imposing an odd-order
kernel. Theorems~\ref{th:main} and~\ref{th:odd} answer these two
questions. We give no least cutoff for the eventual formulas.

The orientation tests and the consistency theorem in \cite{G} play
different roles here. We use the tests without the distinguished
orbit of $n$ letters in the earlier graphs. This requires recovering
the underlying sets from the uncoloured graph. We use consistency
on a restricted family of fibres, giving the proof of the binary
specialization in Section~\ref{sec:cons}. The large fibres in the
sense of support size require a separate argument. In particular an
unordered partition of $L$ into halves has an orbit of length only
$\BB/2$. At the binary minimum it can support four points per
partition. Both that count and the action on those four points will
matter.

\subsection{Plan of the proof}

A point is a member of the domain of the structure. A letter is a
member of $L$. The bridge from points to letters is formed by the
orbits of the kernel. Each such orbit, called a fibre, will have a
label, either a subset of $L$ or a division of $L$ into halves.

Our lower bounds construct a single permutation of the points with
the following property. On each ordered pair it can be imitated by
some group element, which may depend on the pair. This is enough to
preserve every binary relation. In the exceptional graph case we will
occasionally need to imitate its action on the pair as an unordered
set. On the labels of the original fibres the permutation acts like
an odd permutation of $L$. This last assertion contradicts membership
in the full group. There is one intermediate construction in the
odd-kernel proof where we instead fix all original labels and force
an element into the kernel.

Here are the main issues in carrying this out.
\begin{enumerate}
\item Inside the full group, take a subgroup minimal subject to
surjecting onto $A$. The kernel shrinks and its orbits may refine
the previous fibres. Section~\ref{sec:labels} classifies the labels
for both actions and relates them under refinement.
\item An odd relabelling of a small subset can be extended to an
even permutation. Different extensions need not give the same
bijection of the underlying points. Sections~\ref{sec:lifts}--\ref{sec:small} choose these bijections simultaneously.
\item Near the middle rank we need more freedom in choosing
bijections. Section~\ref{sec:ind} shows that a dependence between
kernel actions on two different labels would give a central extension
of $A$ splitting on small alternating groups. The global splitting
then contradicts minimality. We never require the original extension
to split.
\item The choice on the middle layers is made in
Sections~\ref{sec:oddlow} and~\ref{sec:evenlow}. In odd degree,
exchanging disjoint supports distinguishes the ordered and unordered
problems. In even degree the main issue is the interaction between
two ways of associating a sign to an unordered partition.
\item Sections~\ref{sec:exchange}--\ref{sec:cyclic} give the exact
constructions. Sections~\ref{sec:rigid}--\ref{sec:split} determine the actions
at graph equality. The final bounds for odd kernels start in
Section~\ref{sec:oddker}.
\end{enumerate}

\section{Pairs, kernels and relabelling}\label{sec:pairs}

\subsection{What a pair can detect}

Permutation products act from the rightmost factor first. For
$D\le\Sym(\Omega)$ its $2$-closure consists of the permutations $u$
such that
\begin{equation}\label{eq:witness}
 \text{for all }x,y\in\Omega,\quad
 (ux,uy)=(gx,gy)\quad\text{for some }g\in D .
\end{equation}
In particular $x=y$ is allowed. Equivalently $u$ preserves each orbit
on ordered pairs, also called an orbital. For a simple graph we can
use the weaker condition
\begin{equation}\label{eq:unordered}
      \{ux,uy\}=\{gx,gy\}\quad\text{for some }g\in D
\end{equation}
on each two-element subset, together with the point condition when
there are vertex colours. We refer to $g$ in either formula as a
witness.

\begin{lemma}\label{lem:witness}
Let $D\le\Aut(\XX)$. A permutation satisfying \eqref{eq:witness}
belongs to $\Aut(\XX)$ for any binary structure $\XX$. For a
graph with individually named symmetric relations and vertex
colours, \eqref{eq:unordered} and the point condition suffice.
\end{lemma}
\begin{proof}
For each tuple the witness preserves its membership or nonmembership
in each named relation. In the symmetric case the order of the two
entries is immaterial. The point condition also covers loops.
\end{proof}

This gives two equivalent forms of the binary question. One can
minimize over binary structures, or over $2$-closed groups admitting
the required quotient. In one direction apply
Lemma~\ref{lem:witness} to the full group. In the other take one
relation for every orbital of the given group. For graphs it is
important that an upper construction actually give a single
symmetric relation. Preserving a family of orbitals can constrain a
permutation more than preserving their union does.

The ordered and unordered conditions also occur in the literature
as $2$-closure and $2^*$-closure. For the classification of abelian
permutation groups in the two coloured representation problems,
see Grech and Kisielewicz \cite{GK}. For background on closures
and their relation to graph isomorphism
see \cite{PVsub,PSV,PV}. For a supersolvable group the composition factors of its pair closure
are cyclic or alternating of prime degree
\cite{PVsub}. Ponomarenko, Skresanov and
Vasil'ev \cite{PSV} prove that the absence of an alternating section
of degree $d\ge25$ is preserved by $k$-closure for $k\ge4$.
Ponomarenko and Vasil'ev \cite{PV} study the cost of finding such
closures. A section here means a quotient of a subgroup. Our
hypothesis concerns an epimorphism from the full group, and our
witnesses concern pairs.

\subsection{The two actions on fibres}

Write $\Gs=\Aut(\XX)$, $\Ks=\ker\pi$, and $M=|\Omega|$. Choose
a subgroup $G\le\Gs$ minimal under inclusion with $\pi(G)=A$.
Write $K=G\cap\Ks$. We use the following terminology throughout.
\[
\begin{array}{c|cc}
 &\text{original}&\text{refined}\\ \hline
 \text{group}&\Gs&G\\
 \text{kernel}&\Ks&K\\
 \text{fibres}&\Ks\text{-orbits}&K\text{-orbits}
\end{array}
\]
A refined fibre is contained in a unique original one. The action
on each family of fibres factors through $A$, since the respective
kernel fixes each of its orbits setwise. The map taking a refined
fibre to its containing original fibre is $A$-equivariant. Indeed,
a single lift in $G$ represents the desired element of $A$ in both
actions.

If $i$ is a refined fibre and $D_i$ its stabilizer in $A$, then
$\pi^{-1}(D_i)\cap G$ is its setwise stabilizer in $G$. The group
induced by $K$ on $i$ will be denoted by $H_i\le\Sym(i)$. It is
transitive even if the setwise stabilizer is much larger. Trivial
groups acting on singleton fibres are allowed.

\begin{lemma}\label{lem:nil}
Every Sylow subgroup of $K$ is normal in $G$. In particular $K$
is nilpotent. Every nontrivial quotient of an image of $K$ has
a further quotient of prime order.
\end{lemma}
\begin{proof}
Let $P$ be a Sylow subgroup of $K$. Conjugating it by an element
of $G$ gives a Sylow subgroup of $K$, since $K$ is normal. By
Sylow conjugacy inside $K$ we have
\[
                         G=K N_G(P).
\]
Thus $N_G(P)$ still maps onto $A$. Minimality of $G$ makes it all
of $G$. Distinct normal Sylow subgroups commute because their
commutators belong to their intersection. Hence $K$ is a direct
product of its Sylow subgroups. Its images are again such products
after removing trivial factors. A nontrivial finite $p$-group has
a quotient of order $p$, for example by induction using a central
subgroup of order $p$.
\end{proof}

We use nilpotence only after passing to $G$. There is no solubility
condition on $\Ks$ in the first theorem.

\subsection{Forcing a nontrivial action on the fibres}

We recall the form of the unaffected stabilizer theorem that we
need. This is the input in \cite[Lemma 4.1]{G}.

\begin{lemma}[Babai]\label{lem:babai}
Let a finite group $D$ act faithfully on a nonempty set of size $v$.
Suppose that $\psi:D\to A_h$ is onto, $h>8$ and $v<2^{h-2}$.
Some point stabilizer has proper image under $\psi$. In particular
the kernel cannot be transitive.
\end{lemma}
\begin{proof}
In \cite[Theorem 8.3.5]{GI} the numerical hypothesis is
$h>\max\{8,2+\log_2 v_0\}$, where $v_0$ is the length of the largest
orbit. It holds since $v_0\le v$. If every point stabilizer mapped
onto $A_h$, every point would be unaffected. The cited theorem would
then make the pointwise stabilizer of the whole domain map onto
$A_h$, contradicting faithfulness. When the kernel is transitive
one may follow any lift by a kernel element taking the image of a
chosen point back to that point. This would give precisely the
excluded situation.
\end{proof}

\begin{corollary}\label{cor:faith}
If $n>8$ and $M<2^{n-2}$, the actions of $A$ on both the original
and the refined fibres are faithful.
\end{corollary}
\begin{proof}
If the action on one of these families is trivial, each point and
its image under any element of the corresponding group lie in the
same kernel orbit. The correction in Lemma~\ref{lem:babai} applies
at each point separately. This contradicts the lemma for the faithful
action on $\Omega$. Each fibre action is therefore nontrivial, and
simplicity of $A$ proves faithfulness.
\end{proof}

In the sequel $n$ is always sufficiently large. In particular we can
and do assume
\begin{equation}\label{eq:scope}
                       4\BB < 2^{n-2}.
\end{equation}
For the first two minima we will work up to and including the relevant
candidate value, so as to keep the equality cases available. The
strict inequality on the right of \eqref{eq:scope} will also be
the sole order restriction at the start of the odd-kernel argument.

\section{Labels of small-index stabilizers}\label{sec:labels}

For $U\subseteq L$, the group $\Alt(U)$ permutes $U$ evenly and
fixes its complement pointwise. Put
\[
        \Aff{S}=\Alt(L\setminus S),\qquad
        A_{\{S\}}=\{a\in A:aS=S\}.
\]
The first of these groups fixes $S$ pointwise. For $n=2s$ let
$\PP$ be the set of unordered partitions $J=\{U,U^c\}$ with both
parts of size $s$, and put
\[
     W_J=\Stab_A(J),\qquad P_J=\Alt(U)\times\Alt(U^c).
\]
Our estimates must cover stabilizers of index up to $2^{n-2}$.
This permits indices larger than a fixed multiple of $\BB$.
The following classification keeps the middle partitions in the
statement.

\begin{proposition}\label{prop:labels}
If $D\le A$ and $[A:D]<2^{n-2}$, exactly one of the following holds.
\begin{enumerate}
\item There is a unique $S$ with $|S|<n/2$ and
\[
                      \Aff{S}\le D\le A_{\{S\}} .
\]
We call $S$ an ordinary label or support. The empty label corresponds
to $D=A$.
\item The number $n$ is even, and there is a unique $J\in\PP$ with
\[
                         P_J\le D\le W_J .
\]
We call $J$ a partition label.
\end{enumerate}
These assignments commute with the action of $A$ by conjugation
on the subgroups.
\end{proposition}

Support bounds for symmetric circuits, for example those of
Anderson and Dawar \cite[Section 3]{AD}, likewise relate orbit
lengths to small sets of letters. The distinction here is that an
index comparable to $2^n/\sqrt n$ brings unordered divisions into
halves into the very range in which the minimum occurs.

The size restriction permits many different groups between the two
bounds in the ordinary case. In particular the proposition does not
identify the fibre with its support. There can be several fibres
having that support, and each can have several points.

\subsection{Transitive projections}

We first record estimates on a set of $h$ letters. Only the asymptotic
versions as $h\to\infty$ are used.

\begin{lemma}\label{lem:trans}
Let $D_0\le S_h$ be transitive and not contain $A_h$.
\begin{enumerate}
\item If $D_0$ is primitive, its index divided by $2^h$ tends to
infinity uniformly in $D_0$.
\item The same conclusion holds if $D_0$ preserves a partition into
$\ell\ge3$ blocks of size $t\ge2$.
\item In all cases, for sufficiently large $h$,
\[
       [S_h:D_0]\ge \tfrac12\binom h{\lfloor h/2\rfloor}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Bochert's base bound gives a base of size at most $h/2$ in the
primitive case. See \cite[Chapter 5]{DM} and the introduction of
\cite{HLM}. The images of the base points determine a group element.
For a base of size $b$ this gives $|D_0|\le h!/(h-b)!$ and index
at least $\lfloor h/2\rfloor!$. This proves the first assertion.

For a preserved block system the index is bounded below by the number
of partitions of the specified type,
\[
             I(t,\ell)=\frac{h!}{(t!)^\ell\ell!},
                     \qquad h=t\ell.
\]
Using $h!\ge(h/e)^h$, $t!\le t^t$ and $\ell!\le\ell^\ell$ gives
\[
        I(t,\ell)^{1/h}\ \ge\ \ell^{1-1/t}/e
                            \ \ge\ \sqrt{\ell}/e .
\]
Choose a fixed $\ell_0$ with $\sqrt{\ell_0}/e>2$. For all
$\ell\ge\ell_0$ this is a uniform exponential gain. For each
$3\le\ell<\ell_0$, Stirling's formula gives
\[
                \log I(t,\ell)=h\log\ell+O_\ell(\log h).
\]
There are only finitely many such $\ell$, which proves the stated
uniformity. For $\ell=2$ the number of partitions is exactly
$\binom h{h/2}/2$. Every imprimitive transitive group preserves
some nontrivial block system. This proves the final assertion.
\end{proof}

\begin{lemma}\label{lem:majority}
Suppose $D$ is as in Proposition~\ref{prop:labels} and has an orbit
of size $h=n-a>n/2$, with $a>0$. If $S$ is the complement of that
orbit, then $\Aff{S}\le D$.
\end{lemma}
\begin{proof}
Let $D_0$ be the transitive projection onto the large orbit. Since
$|D|\le |D_0|a!$, failure of $D_0$ to contain $A_h$ implies
\begin{align}
 [A:D]&\ge \tfrac12\binom na[S_h:D_0]\notag\\
      &\ge \tfrac14\binom na\binom h{\lfloor h/2\rfloor}.
                                              \label{eq:proj}
\end{align}
The second factor is at least $c2^h/\sqrt n$ for an absolute
$c>0$, uniformly since $h>n/2$. To compare with $2^n$ put
$u_a=2^{-a}\binom na$. The ratio $u_{a+1}/u_a=(n-a)/(2a+2)$
decreases. The minimum on $1\le a\le s$ is therefore at one end.
We have
\[
                   u_1=n/2,\qquad u_s=2^{-s}\BB,
\]
and the latter exceeds $n/2$ for large $n$. Thus
\eqref{eq:proj} is at least $c\sqrt n\,2^n/8$, a contradiction.

We must still separate the two projections of $D$. Let $N$ be the
kernel of its action on $S$. Its projection $N_0$ on the large orbit
is normal in $D_0$. If $N_0$ misses $A_h$ as a subgroup, then
$N_0\cap A_h=1$ by simplicity. Hence $[N_0,A_h]=1$. The centralizer
of $A_h$ in $S_h$ is trivial for $h\ge4$, since an element centralizing
all three-cycles preserves their supports and so fixes each point.
It follows that $N_0=1$, and also $N=1$. But then
$h!/2\le |D|\le a!$, impossible for $h>a$ and $h$ large.
Consequently $N$ contains all even permutations on the large orbit
fixing its complement. This is $\Aff{S}$.
\end{proof}

\subsection{The two halves}

\begin{proof}[Proof of Proposition~\ref{prop:labels}]
If $D$ is transitive and proper, Lemma~\ref{lem:trans} with $h=n$
forces a division into two halves. Indeed the index in $A$ is half
the index in $\Sym(L)$. When $D=A$ the empty support works. The
intransitive case with a majority orbit is Lemma~\ref{lem:majority}.

Suppose all orbits have size at most $s$. The order of $D$ is bounded
by the product of the factorials of the orbit sizes. Moving one
letter from a part of size $b$ to one of size $a\ge b$ increases
this product by $(a+1)/b$, with parts of size zero discarded.
For $n=2s+1$ we obtain the bound $s!s!1!$, hence
\[
                   [A:D]\ge \tfrac{s+1}{2}\BB .
\]
For $n=2s$ with at least three parts we obtain $s!(s-1)!1!$.
Indeed one can first maximize the largest part up to $s$, retaining
at least two letters in the remaining parts, and then maximize
the second part subject to retaining a third. This gives
$[A:D]\ge s\BB/2$. Both lower bounds exceed $2^{n-2}$ eventually.
The remaining possibility is a division into two orbits of size $s$.

In either case giving a partition $J$, we have $D\le W_J$.
The partitions form one $A$-orbit. A transposition inside one
half corrects the parity of any map of partitions. Thus
\[
      [A:W_J]=\BB/2,\qquad [W_J:D]<2^{n-1}/\BB=O(\sqrt n).
\]
For sufficiently large $n$ the latter index is smaller than $s$.
Each alternating factor of $P_J$ acts trivially on the cosets of $D$
in $W_J$. Indeed an action that is nontrivial would embed $A_s$
in $S_{s-1}$ by simplicity, contrary to the orders. Both factors
therefore lie in $D$.

For ordinary labels the complement of $S$ is the unique orbit of
size greater than $n/2$. A partition stabilizer containing $P_J$
either acts transitively or has two equal orbits. Moreover $P_J$
cannot preserve a different partition into halves. Its action on
two blocks is trivial by perfectness, and a half fixed by $P_J$
is one of its two orbits. This proves uniqueness, mutual exclusion
and, by conjugation, equivariance.
\end{proof}

\subsection{Fibre labels and their refinement}

Apply Proposition~\ref{prop:labels} to the stabilizer in $A$ of
each fibre, original or refined. The index is at most the number
of points $M$. We write $\ell(i)$ for the resulting label. For an
ordinary label of size $a$, the full orbit of labels has size
$\binom na$. This follows from transitivity of $A$ on $a$-sets,
using a transposition in the complement to correct parity. The
orbit of a partition label has length $\BB/2$.

Within either family of fibres let $\Omega_D$ be the union of the
fibres of label $D$ and write $q_D=|\Omega_D|$. We specify the
family when needed. By equivariance, $q_D$ is constant on each
orbit of labels. In particular
\begin{equation}\label{eq:cost}
       q_S\binom n{|S|}\le M,\qquad
       q_J\BB/2\le M .
\end{equation}
Contributions from different label orbits can be added. The quantities
$q_D$ count points, even when a fibre is not a singleton.

\begin{lemma}\label{lem:refine}
Let $i$ be a refined fibre contained in an original fibre $i^\star$.
\begin{enumerate}
\item If $\ell(i)=S$ is ordinary, $\ell(i^\star)$ is an ordinary
subset of $S$.
\item If $\ell(i)=J$ is a partition, $\ell(i^\star)$ is $J$ or
the empty set.
\item Suppose in addition that $\ell(i)=S$ is ordinary, with
$|S|\ge5$, and that $\Alt(S)$ fixes $i$. Then $\ell(i^\star)$
is $S$ or the empty set.
\end{enumerate}
\end{lemma}
\begin{proof}
The stabilizer of $i$ in $A$ fixes $i^\star$ by equivariance.
In the first case this stabilizer contains $\Aff{S}$. The orbit
$L\setminus S$ is too large to be contained in any ordinary support.
Nor can $\Aff{S}$ preserve a partition into halves. If it did, it
would fix the halves individually by perfectness, and neither half
could contain that orbit. This proves the first assertion. For the
second use the two orbits of $P_J$, as in the uniqueness argument.
In the third case the original support is a subset of $S$ invariant
under $\Alt(S)$, so transitivity gives the conclusion.
\end{proof}

\begin{lemma}\label{lem:detect}
Assume $M<2^{n-2}$. An odd permutation $\sigma$ of $L$ cannot
induce on all original labels the same action as any element of
$A$. If $u\in\Gs$ fixes all original labels, then $u\in\Ks$.
\end{lemma}
\begin{proof}
Some original label is nonempty, since otherwise every fibre would
be fixed by $A$, contrary to Corollary~\ref{cor:faith}. The natural
$\Sym(L)$-action on its orbit of labels is faithful. Indeed the
restriction to $A$ is nontrivial, hence faithful. The kernel in
$\Sym(L)$ centralizes $A$, since the commutator of two normal
subgroups belongs to their intersection. The centralizer is trivial.
Every element of $\Gs$ acts on original labels through $\pi$.
Both conclusions follow.
\end{proof}

To apply this lemma it is enough to know where each refined fibre
is sent. A proposed point permutation need not preserve the original
fibre system \emph{a priori}. Once witnesses place it in $\Gs$, it
does preserve that system. For each refined $i$, the containing
original fibre of its image is then the image of $i^\star$. This
order of the argument will be used several times.

\section{Pointwise lifting}\label{sec:lifts}

We next consider the refined action of $G$. If $S$ is an ordinary
label, every element of the preimage of $\Aff{S}$ in $G$ preserves
each fibre labelled $S$. The induced permutation group on a single
such fibre is no larger than $H_i$. We give the argument to keep
track of the bound when $M$ approaches $2^{n-2}$.

\begin{lemma}\label{lem:single}
Suppose $M<2^{n-2}$ and $\ell(i)=S$ is ordinary. Every element
of $\Aff{S}$ has a lift in $G$ fixing $i$ pointwise.
\end{lemma}
\begin{proof}
Write $a=|S|$ and $h=n-a$. The product formula
\[
       \binom na=\prod_{j=0}^{a-1}\frac{n-j}{a-j}\ge 2^a
\]
holds because $a\le n/2$, with the empty product understood when
$a=0$. By \eqref{eq:cost},
\[
                     |i|\le q_S<2^{h-2}.
\]
Put $E=\{g\in G:\pi(g)\in\Aff{S}\}$ and let $N$ be the kernel
of its action on $i$. Then $\pi(N)$ is normal in $\Aff{S}$.
If $\pi(N)=1$, the faithful permutation group $E/N$ on $i$ maps
onto $A_h$ with transitive kernel $K/N$. This contradicts
Lemma~\ref{lem:babai}, as $h>8$. Simplicity gives
$\pi(N)=\Aff{S}$. For the assertion about the induced action,
compare an arbitrary lift to one fixing $i$ pointwise. Their
quotient belongs to $K$.
\end{proof}

\begin{lemma}\label{lem:several}
Let $T\subseteq L$ with $|L\setminus T|\ge5$. Every element of
$\Aff{T}$ lifts to an element of $G$ fixing pointwise all refined
fibres whose labels are ordinary subsets of $T$.
\end{lemma}
\begin{proof}
Work in the inverse image $E$ of $\Aff{T}$ in $G$. Every fibre in
question is $E$-invariant. Its pointwise stabilizer is a normal
subgroup of $E$ surjecting onto $\Aff{T}$ by Lemma~\ref{lem:single},
since a lift of a specified permutation in $\Aff{T}$ already lies
in $E$. If $N_1,N_2$ are two such normal subgroups, then
\[
       [N_1,N_2]\le N_1\cap N_2,\qquad
       \pi([N_1,N_2])=[\Aff{T},\Aff{T}]=\Aff{T}.
\]
Iterate over the finite family. For an empty family any lift works.
\end{proof}

For labels very close to the middle rank we can fix all their
points at once by a simpler order comparison. For an ordinary $S$
consider the two blocks $S,S^c$ and put
$P_S=\Alt(S)\times\Alt(S^c)$. For a partition $J$ use the blocks
of $J$ and $P_J$ as before. When writing $P_D$ for either product
we call the two sets the blocks of $D$.

\begin{lemma}\label{lem:blocklift}
Suppose both blocks of $D$ have size at least five, and $q_D$ in
the refined action is smaller than the size of either block. Then
every element of $P_D$ has a lift fixing $\Omega_D$ pointwise.
In particular $P_D$ fixes each refined fibre over $D$.
\end{lemma}
\begin{proof}
For one block $U$ take the preimage $E$ of $\Alt(U)$. The set
$\Omega_D$ is $E$-invariant. Its pointwise stabilizer $N$ in $E$
maps to a normal subgroup of $\Alt(U)$. If that image were trivial,
$E/N$ would have order at least $|U|!/2$, although it embeds in
$S_{q_D}$ with $q_D<|U|$. Thus $\pi(N)=\Alt(U)$. Multiply lifts
for the two blocks. The lifts need not commute in $G$.
\end{proof}

\subsection{Even completions}

Fix $\sigma\in\Sym(L)$, usually odd. On any subset $T$ leaving at
least two letters outside, some $a\in A$ agrees with $\sigma$
pointwise on $T$. We call $a$ an even completion on $T$. One may
take $\sigma$ followed on its right by a transposition outside
$T$ if a change of parity is needed.

For a refined fibre with ordinary support $S$ put
\[
                    \sigma\cdot i = a i
\]
for any even completion $a$ on $S$. If $a'$ is another, then
$a^{-1}a'\in\Aff{S}$ and fixes $i$. The definition is consequently
independent of the completion. It gives a permutation of the ordinary
fibres carrying the support $S$ to $\sigma S$. Indeed the composition
of two completions, the second chosen on the image support, gives a
completion of the composition. The same rule is valid for original
ordinary fibres.

For $\sigma$ odd the induced bijection of fibres specifies no
particular bijections of their points. Lemma~\ref{lem:single} shows
that, once a reference lift is chosen, composing its restriction
on the right with elements of $H_i$ gives exactly the possible maps
on that fibre. A single kernel element might impose dependencies
between these choices on different fibres. The next two sections
deal with these dependencies when the supports are small.

\section{Consistency with binary coset constraints}\label{sec:cons}

We give the binary form of \cite[Theorem 3.2]{G}. The proof below
specializes its elimination argument. In this form deleting one
letter creates only extra unary constraints, so the step that keeps
the symmetries after substitution can be isolated quite explicitly.

\subsection{The consistency statement}

Let $V$ be a finite set of variables. Variable $i$ takes values in
a group $H_i$ and has a support $S_i\subseteq L$ of size at most $d$.
At this stage the groups can be arbitrary. We include a constraint
for every singleton or two-element subset $I$ of $V$. Its allowed
tuples form a left coset
\[
                  a_I C_I\subseteq H_I:=\prod_{i\in I} H_i
\]
of a subgroup $C_I$. An unconstrained tuple has $C_I=H_I$.
The restriction to $U\subseteq L$ retains the variables
$V[U]=\{i:S_i\subseteq U\}$ and all constraints having all their
variables there. An assignment solving all the retained constraints
is called a solution on $U$.

We use the word consistency for restrictions indexed by the
underlying letters. In the broader literature on local consistency
in constraint satisfaction, see for instance Dalmau and Opr\v{s}al
\cite{DO}, one often restricts the number of variables. These
parameters behave differently here. Even a restriction to one
letter can involve arbitrarily many variables on the same support.

The homogeneous instance replaces all allowed cosets by their
subgroups. A homogeneous symmetry over $\tau\in\Sym(L)$ permutes the
variables by some $\rho$ with $S_{\rho i}=\tau S_i$. It gives
isomorphisms $\alpha_i:H_i\to H_{\rho i}$ whose products, with the
corresponding reindexing, take $C_I$ onto $C_{\rho I}$. We call this
symmetry trivial on $T$ if $\rho i=i$ and $\alpha_i$ is the identity
for every $i\in V[T]$.

\begin{theorem}[Binary consistency, after Ganz]\label{th:cons}
Suppose that for every $T\subseteq L$ of size at most $2d$, every
even permutation fixing $T$ pointwise has a homogeneous symmetry
over it trivial on $T$. Suppose also that every restriction to at
most $2d+2$ letters has a solution. Then the full instance has
a solution. If $|L|\ge2d+3$, every solution on the complement of
one letter extends to a solution on $L$.
\end{theorem}

Only the homogeneous instance must have the indicated symmetries.
In particular, even on variables that the symmetry interchanges,
there need be no relation between the translates $a_I$.
The parameters that occur after deleting a letter will be the values
of a solution on the remaining letters. They need not be symmetric
either. This feature is useful for nonabelian kernel actions.

Two elementary identities suffice for manipulating the cosets. In
a group, $x,y\in aC$ implies $x^{-1}y\in C$, and $x\in aC$, $h\in C$
implies $xh\in aC$. A nonempty intersection of left cosets is a left
coset of the intersection of the subgroups, since any common element
can serve as the left translate throughout. We use these rules also
for direct products. In particular no interchange of factors inside
a coordinate will be needed.

\subsection{Extending a partial solution locally}

We prove the theorem by induction on $d$ and then on $|L|$ at fixed
$d$. If $d=0$, the restriction to the empty set contains every
variable. If $|L|\le2d+2$, the full instance is a local restriction.
Assume then that $d\ge1$ and $|L|\ge2d+3$.

Choose $x\in L$, put $L'=L\setminus\{x\}$, and call variables
supported in $L'$ old. The other variables, called new, have $x$ in
their supports. A permutation of $L'$ can be extended by fixing $x$.
Any homogeneous symmetry over that extension preserves the old
variables as a family. This verifies the symmetry hypothesis for
the instance restricted to $L'$, since triviality is required only on
the old variables supported in the given $T\subseteq L'$. Induction
therefore gives a solution on $L'$. Fix any such solution $b$.

\begin{lemma}\label{lem:cons-local}
For every $U\subseteq L'$ with $|U|\le2d$, some solution on
$U\cup\{x\}$ agrees with $b$ on $V[U]$.
\end{lemma}
\begin{proof}
There are distinct letters $y,z$ outside $U\cup\{x\}$. Take a
local solution $c$ on $U\cup\{x,y\}$. On $U\cup\{y\}$ both $c$
and $b$ solve the same restrictions, so the tuple $c^{-1}b$ there
is homogeneous. Use a homogeneous symmetry over $(y\,x\,z)$
trivial on $U$. It transports this tuple to a homogeneous solution
$h$ on $U\cup\{x\}$, still equal to $c^{-1}b$ on $V[U]$. Multiply
the restriction of $c$ on the right by $h$. The resulting tuple
solves the original restrictions and has the required old values.
\end{proof}

\subsection{Substituting the old values}

For a new variable $i$ write $F_i=S_i\setminus\{x\}$. Its original
unary coset is denoted by $D_{i,0}$, with subgroup $C_{i,0}$. For
each old $j$ write, in coordinate order $i,j$,
\begin{align*}
  D_{i,j}&=\{v\in H_i:(v,b_j)\in a_{\{i,j\}}C_{\{i,j\}}\},\\
  C^0_{i,j}&=\{h\in H_i:(h,1)\in C_{\{i,j\}}\}.
\end{align*}
We have $|F_i\cup S_j|\le 2d-1$. Lemma~\ref{lem:cons-local}
gives a point in $D_{i,j}$, and division by this point identifies
$D_{i,j}$ as a left coset of $C^0_{i,j}$. The new unary condition
will be
\begin{equation}\label{eq:unary}
              D_i=D_{i,0}\cap\bigcap_{j\ {\rm old}} D_{i,j}.
\end{equation}
The following argument proves that we can test all the parameters
for $i$ on a small collection of letters.

\begin{lemma}\label{lem:cons-move}
Suppose $U\subseteq L'$ has size $2d$ and contains $F_i$. For
every old $j$ there is an old $j'$ supported in $U$ such that
$D_{i,j}=D_{i,j'}$.
\end{lemma}
\begin{proof}
If $S_j\not\subseteq U$, put $F=F_i\cup S_j$.
Choose $p\in S_j\setminus U$, $q\in U\setminus F$ and
$r\notin F\cup\{x,q\}$. These choices are possible since
$|F|\le2d-1$. Lift $(p\,q\,r)$ to a homogeneous symmetry trivial
on $S_i$. It fixes $i$ and all its values. It takes $j$ to an old
variable $j_1$ with
\[
                    S_{j_1}=(S_j\setminus\{p\})\cup\{q\}.
\]
The image of the identity in $H_j$ is the identity in $H_{j_1}$.
Therefore $C^0_{i,j}=C^0_{i,j_1}$.

The same argument cannot be applied to the values $b_j,b_{j_1}$.
Instead apply Lemma~\ref{lem:cons-local} on $F\cup\{q\}$,
whose size is at most $2d$. It supplies one value of $i$ compatible
with both prescribed old values. The two cosets of the same subgroup
have a point in common, so $D_{i,j}=D_{i,j_1}$. At each repetition
one fewer letter of the old support lies outside $U$. This proves
the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:cons}]
Give the new variables supports $F_i$ in $L'$, keep the binary
constraints on pairs of new variables, and use \eqref{eq:unary} for
their unary conditions. For any $U$ of size $2d$ in $L'$, the solution
from Lemma~\ref{lem:cons-local} works on all new variables with
$F_i\subseteq U$. Indeed, for each old parameter use
Lemma~\ref{lem:cons-move} to substitute one supported in $U$.
This shows at once that every $D_i$ is nonempty and that the new
instance has solutions locally on at most $2d$ letters.

The subgroup of the new unary coset is
$C_{i,0}\cap\bigcap_{j\ {\rm old}} C^0_{i,j}$. A homogeneous
symmetry fixing the letter $x$ transports these subgroups, since it
permutes the old family and takes identities to identities.
For $T\subseteq L'$ with $|T|\le2(d-1)$, extend an even permutation
fixing $T$ by fixing $x$ and choose a homogeneous symmetry trivial on
$T\cup\{x\}$. It is trivial on $T$ for the new supports. The new
instance thus meets the symmetry hypothesis with bound $d-1$,
and its local bound is $2(d-1)+2=2d$. Induction on $d$ gives
a solution on all new variables. Joining it to $b$ proves both
claims.
\end{proof}

\section{One permutation on the small fibres}\label{sec:small}

We now specify the coset instance used in the proof. This is the
point at which the order of the two factors in a coset calculation
matters. A lift realizing an even completion gives a map between
two different fibres. Only after choosing a reference map do the
variables take values in groups.

\begin{proposition}\label{prop:small}
Suppose $M<2^{n-2}$ and $2d\le n-5$. Let $\mathcal I$ be the
refined fibres with ordinary supports of size at most $d$. For each
$\sigma\in\Sym(L)$ there are bijections
\[
                         u_i:i\longrightarrow \sigma\cdot i
                             \qquad(i\in\mathcal I)
\]
such that for every one or two of these fibres a single element of
$G$ acts on the entire specified fibres by the chosen bijections and
projects to an even completion on the union of their supports.
\end{proposition}

\begin{proof}
For each $i$ choose a lift $v_i'$ of an even completion on $S_i$
and put $v_i=v_i'|_i$. We seek maps of the form $u_i=v_i h_i$,
where $h_i\in H_i$. For a singleton or pair $I\subseteq\mathcal I$
put $T_I=\bigcup_{i\in I}S_i$. Choose a lift $w_I$ of one even
completion on $T_I$. The joint image of $K$ is
\[
    C_I=\{(k|_i)_{i\in I}: k\in K\}\ \le\ \prod_{i\in I}H_i .
\]
The tuples to be allowed in this product form the coset
\begin{equation}\label{eq:coset}
             \bigl(v_i^{-1}(w_I|_i)\bigr)_{i\in I}\ C_I .
\end{equation}
To check membership of the translating tuple in the product,
observe that $(v_i')^{-1}w_I$ projects into $\Aff{S_i}$. Lemma
\ref{lem:single} says its restriction belongs to $H_i$.

Every tuple in \eqref{eq:coset} is witnessed by $w_I k$ for some
$k\in K$. Conversely, let $z$ be any lift of any even completion
on $T_I$. Then $w_I^{-1}z$ projects into $\Aff{T_I}$. By
Lemma~\ref{lem:several} the same projection has a lift $z_0$
fixing every $i\in I$ pointwise, because $|T_I|\le 2d\le n-5$.
The element $k=w_I^{-1}z z_0^{-1}$ lies in $K$ and $w_I k$ agrees
with $z$ on all these fibres. This proves the formula and its
independence of the choice of $w_I$.

Consider now $T$ of size at most $2d$ and an even $\tau$ fixing it
pointwise. Choose a lift $g$ by Lemma~\ref{lem:several} fixing
all the fibres supported in $T$ pointwise. It permutes $\mathcal I$
and transports the values by
\[
     H_i\longrightarrow H_{gi},\qquad h\longmapsto
          (g|_i) h (g|_i)^{-1}.
\]
This sends the joint images to the corresponding joint images
because $gKg^{-1}=K$. Thus we have a homogeneous symmetry trivial
on $T$. Finally, if $|U|\le 2d+2$, at least three letters lie outside
$U$. One lift of an even completion on $U$ gives a solution of every
constraint supported there by the already proved characterization.
Theorem~\ref{th:cons} now applies. Its solution supplies the maps
$u_i$.
\end{proof}

\subsection{What remains after consistency}

The maps in the proposition permute the union of the small fibres.
Indeed on fibre indices their effect is the completion rule, a
bijection. For each small fibre the chosen map is witnessed on the
whole fibre. For a pair of them the same witness works for all point
pairs from those fibres.

In the rest of the construction the requirements will often be
weaker. Suppose the chosen images of a pair of points are specified,
and a lift of an even permutation sends their fibres to the required
target fibres. If the joint image on the two source fibres is the
whole product $H_i\times H_j$, precomposition by an element of $K$
allows the lift to send the two points to any prescribed points of
the targets. This uses only the transitivity of the two actions.

\begin{lemma}\label{lem:adjust}
Suppose $i\ne j$, the image of $K$ on $i,j$ is $H_i\times H_j$,
and $a\in A$ takes $i,j$ to $i',j'$, respectively. Given
$x\in i$, $y\in j$, $x'\in i'$, $y'\in j'$, some lift of $a$ in
$G$ sends $x,y$ to $x',y'$, respectively.
\end{lemma}
\begin{proof}
For a lift $g$ of $a$, choose separately elements of $H_i,H_j$
taking $x,y$ to $g^{-1}x',g^{-1}y'$. Their simultaneous preimage
$k\in K$ exists by the product hypothesis. Use $gk$.
\end{proof}

The product hypothesis will only be used when the labels are
different. Even very small fibres on the same label might carry
coupled actions. We keep one witness on the entire label in that
case. For pairs of small fibres of different labels no product
hypothesis is needed either, by Proposition~\ref{prop:small}.

\section{Independence on distinct labels}\label{sec:ind}

We prove an independence principle for a label with few points
relative to both of its blocks. It applies uniformly to a bounded
number of points at the central binomial scale and to a growing
number of points in the proof for odd kernels.

\begin{proposition}\label{prop:ind}
Let $M<2^{n-2}$. Let $i,j$ be refined fibres with different labels
$D,E$. Assume both blocks of $D$ have size at least eight and
$q_D$ is smaller than both block sizes. Assume also that one of
the following holds.
\begin{enumerate}
\item $E=T$ is ordinary and $L\setminus T$ meets both blocks of $D$.
\item $E$ has two blocks of size at least eight and $q_E$ is
smaller than both block sizes. The two unordered divisions into
blocks given by $D$ and $E$ are different.
\end{enumerate}
Then the image of $K$ on $i,j$ is $H_i\times H_j$.
\end{proposition}

We will use the first alternative when $T$ is small and $D$ large.
For instance if $D=S$ is ordinary, $T\ne S$ and $|T|\le |S|$,
then $S\setminus T\ne\varnothing$ and $|S\cup T|<n$. The complement
of $T$ meets both blocks. If $D$ is a partition this follows at once
from $|T|<n/2$. The second alternative deals, in particular, with
two distinct partitions into halves.

\subsection{From a subdirect product to a character}

Let $C$ be the joint image of $K$ in $H_i\times H_j$. It projects
onto both factors. We recall the two-factor argument in Goursat's
lemma, for which see also \cite[Theorem 2.1]{BSZ}. Put
\[
 U_i=\{v\in H_i:(v,1)\in C\},\qquad
 U_j=\{w\in H_j:(1,w)\in C\}.
\]
Conjugation by pairs in $C$ shows that $U_i\lhd H_i$ and
$U_j\lhd H_j$. The rule $vU_i\mapsto wU_j$ for $(v,w)\in C$
defines an isomorphism. Indeed changing only the second coordinate
changes it by an element of $U_j$, and changing the first by a
factor in $U_i$ can be done while leaving the second fixed.
Multiplication of pairs and interchange of the two coordinates
prove the assertion.

If $C$ is proper, this common quotient is nontrivial. Identifying
the two quotients by the displayed rule makes the two resulting maps
from $K$ identical. By Lemma~\ref{lem:nil} there is a further
quotient of order $p$ for a prime $p$. Thus there is a nonzero
homomorphism
\begin{equation}\label{eq:char}
                  \chi:K\longrightarrow C_p
\end{equation}
factoring through both restrictions $K\to H_i$ and $K\to H_j$.
It is essential here that the homomorphisms agree on $K$. Having
abstractly isomorphic quotients of $H_i$ and $H_j$ alone would
not suffice.

Conjugation on $\operatorname{Hom}(K,C_p)$ factors through $A$, since inner
automorphisms of $K$ are trivial on homomorphisms into an abelian
group. More explicitly, with $g$ any lift of $a\in A$, we have
\[
                (a\chi)(k)=\chi(g^{-1}kg).
\]
If $\chi$ factors through the action on a fibre $i$ and $g$ fixes
that fibre pointwise, then $a\chi=\chi$. Even a lift chosen
separately for each $a$ suffices for invariance.

\subsection{Generating the alternating group}

\begin{lemma}\label{lem:gen}
If $U,V\subseteq L$ each have at least three elements and intersect,
then $\Alt(U)$ and $\Alt(V)$ generate $\Alt(U\cup V)$.
\end{lemma}
\begin{proof}
Suppose first that $a,b$ are distinct common letters. For each
$c\in V\setminus U$ we have $(a\,b\,c)$ and its inverse.
Conjugating by $\Alt(U)$ gives all three-cycles on $c$ and two
letters of $U$. For $|U|=3$ this uses both orientations of the
cycle, since $\Alt(U)$ is transitive on the unordered pairs.
These cycles and $\Alt(U)$ generate $\Alt(U\cup\{c\})$.
Adjoin the remaining letters one at a time.

If the intersection is $\{a\}$, take $b,c\in U\setminus\{a\}$
distinct and an element of $\Alt(V)$ sending $a$ to some
$d\ne a$. Conjugating $(a\,b\,c)$ gives $(d\,b\,c)$, so we can
first adjoin $d$ to $U$ by the previous argument and then use the
two common letters $a,d$.
\end{proof}

By Lemma~\ref{lem:blocklift} the character \eqref{eq:char} is
fixed by $P_D$. In the first case of Proposition~\ref{prop:ind},
Lemma~\ref{lem:single} similarly gives invariance under
$\Alt(L\setminus T)$. Since this set meets both blocks of $D$,
Lemma~\ref{lem:gen} twice gives invariance under $A$.
In the second case Lemma~\ref{lem:blocklift} gives invariance under
$P_E$. One block of $E$ meets both blocks of $D$, since otherwise
the two divisions would coincide. The same generation argument
applies.

The invariance has two consequences. First, $N=\ker\chi$ is normal
in $G$ and $[G,K]\le N$. We obtain a central extension
\begin{equation}\label{eq:central}
       1\longrightarrow K/N\longrightarrow G/N
              \overset{\bar\pi}{\longrightarrow} A
                  \longrightarrow 1,\qquad K/N\simeq C_p .
\end{equation}
Second, $\chi$ factors through the action of $K$ on every translate
of $i$. In fact if $k$ fixes $gi$ pointwise then $g^{-1}kg$ fixes
$i$ pointwise. It is killed by $\chi$, and invariance gives the same
for $k$.

\begin{lemma}\label{lem:local-split}
The extension \eqref{eq:central} splits over every $\Alt(U)$ with
$|U|\le8$.
\end{lemma}
\begin{proof}
Move the label $D$ by an even permutation so that one of the
resulting blocks contains $U$. This is possible by the block sizes
and parity adjustment inside a block. Write $i'=gi$ for the
translated fibre and $D'$ for its label. By Lemma~\ref{lem:blocklift}
every element of $\Alt(U)$ lifts fixing $i'$ pointwise.
Let $R$ be the subgroup in the preimage of $\Alt(U)$ consisting of
elements that fix $i'$ pointwise. Thus $\pi(R)=\Alt(U)$.
The second consequence above gives $R\cap K\le N$. Hence the image
of $R$ in $G/N$ maps isomorphically onto $\Alt(U)$, giving the
section. The pointwise lifts need not have formed a section in $G$.
\end{proof}

\subsection{From local sections to a global section}

We include an elementary presentation argument. It uses the
alternating subgroup presentation of a Coxeter group in type $A$.
For the general presentation and variants see
\cite{BRR,OP}. Only relations involving a bounded number of letters
are needed.

Number the letters from $1$ to $n$. Put $t_r=(r\,\,r+1)$ for
$1\le r<n$, and $x_r=t_1t_r$. For distinct $r,u$ put
$m_{ru}=3$ when $|r-u|=1$, and $m_{ru}=2$ otherwise.

\begin{lemma}\label{lem:present}
The group $A$ has generators $x_r$ and defining relations
\[
   x_1=1,\qquad
   (x_r^{-1}x_u)^{m_{ru}}=1,\qquad
   (x_rx_u^{-1})^{m_{ru}}=1\qquad(r\ne u).
\]
\end{lemma}
\begin{proof}
These relations hold because $x_r^{-1}x_u=t_rt_u$ and
$x_rx_u^{-1}=t_1t_rt_ut_1$. The elements generate all even words
in the adjacent transpositions by grouping such a word into pairs.

In the abstract group given by the displayed presentation, sending
every generator to its inverse defines an automorphism of square
one. It interchanges the two families of relations. Adjoin an
involution $z$ acting by this automorphism, using a semidirect
product. Then $s_r=zx_r$ are involutions satisfying
$(s_rs_u)^{m_{ru}}=1$, and they generate the semidirect product,
since $s_1=z$.

For completeness, these relations bound the order of the group
generated by the $s_r$ by $n!$. Let $H$ be generated by the first
$n-2$ of them. Consider
\[
          v_k=s_{n-1}s_{n-2}\cdots s_k\quad(1\le k<n),
                 \qquad v_n=1 .
\]
The union of the cosets $Hv_k$ is stable under multiplication on
the right by each generator. Indeed $v_k s_r=s_r v_k$ if $r<k-1$,
and the cases $r=k-1,k$ give $v_{k-1},v_{k+1}$ when defined.
For $r>k$, commute $s_r$ past $s_{r-2},\ldots,s_k$ and apply
$s_rs_{r-1}s_r=s_{r-1}s_rs_{r-1}$ to obtain
$v_k s_r=s_{r-1}v_k$. The union contains the identity, giving index
at most $n$. Induction from one generator gives the order bound.
The original abstract group consequently has order at most $n!/2$.
Its epimorphism to $A$ is an isomorphism.
\end{proof}

\begin{lemma}\label{lem:global-split}
Let $n\ge8$. A central extension of $A$ splitting over every
alternating subgroup on at most eight letters splits over $A$.
\end{lemma}
\begin{proof}
On a given set of at least five letters a section, if it exists,
is unique. The pointwise quotient of two sections defines a
homomorphism into the central kernel. This homomorphism is trivial
because the alternating group is perfect.

To lift $x_r$ use the section on any six-letter set containing
$\{1,2,r,r+1\}$. If one letter of the six-letter set is changed
while retaining these mandatory letters, a section exists on the
union of the old and new sets. By uniqueness its restrictions
are the chosen sections on both sets. Any two eligible sets are
connected by such changes, since the optional letters can be replaced
one at a time. The lift of $x_r$ is thus well defined.

For a pair $r,u$, at most six letters occur in
$\{1,2,r,r+1,u,u+1\}$. Extend to a six-letter set. The section
there realizes both chosen lifts and therefore both relations for
that pair. The lift of $x_1$ is the identity. Lemma~\ref{lem:present}
now gives a homomorphism from $A$ to the extension lifting the
identity on $A$.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:ind}]
If the joint image were proper, Lemmas~\ref{lem:local-split}
and~\ref{lem:global-split} would give a section of
\eqref{eq:central}. Its image has index $p$ in $G/N$. The preimage
in $G$ is therefore a proper subgroup still mapping onto $A$.
This contradicts the defining minimality of $G$.
\end{proof}

The conclusion is pairwise. For example, even abstractly the
subgroup of $C_2^3$ consisting of the triples of even sum projects
onto every pair of coordinates without being the full direct product.
In applying the proposition we will adjust two points separately
for each witness, after a global permutation of all points has
already been specified.

\section{Odd degree and unordered witnesses}\label{sec:oddlow}

Let $n=2s+1$. We will prove a little more than the lower bounds,
retaining information about the refined fibres when a bound is
attained. Assume in this section that
\[
                          M\le 4\BB .
\]
Call supports of size at most $s-2$ small and the remaining supports
large. There are no partition labels. The large sizes are $s-1$
and $s$. Since
\[
                \binom{2s+1}{s-1}=\frac{s}{s+2}\BB ,
\]
\eqref{eq:cost} gives at most four points over each large support
for $s>8$. For size $s-1$ we used that $4(s+2)/s<5$ and the
number of points is an integer.

In particular Lemma~\ref{lem:blocklift} holds on both large sizes.
For any two distinct supports of which at least one is large, the
joint image is the full product by Proposition~\ref{prop:ind},
taking the larger support as $D$. This applies separately to
\emph{every} choice of a refined fibre above each support.

\subsection{The fibre orbits over the top rank}

Fix a top support $S$, so $|S|=s$. The quotient of $A_{\{S\}}$
by $\Aff{S}$ is $\Sym(S)$, because either parity on $S$ is possible
by matching the parity on its complement. By Lemma~\ref{lem:blocklift}
the group $P_S$ fixes each fibre above $S$. Hence the action of
$A_{\{S\}}$ there factors through
\[
           A_{\{S\}}/P_S\simeq C_2,
              \qquad a\longmapsto\sgn(a|_S).
\]
The stabilizer orbits of fibres above $S$ thus have one or two
members.

A singleton orbit gives a family with one fibre over each top
support, since the full group $A$ acts transitively on those
supports. We call such a fibre plain. An orbit of two gives a
family identified with the orientations of all top supports.
To check the identification, assign the two fibres over a fixed
$S$ to its two orientations. The action of $A_{\{S\}}$ agrees
with orientation transport. Propagate by the action of $A$ to
all supports. The stabilizer agreement makes this well defined.
At the level of refined fibres, the completion rule from
Section~\ref{sec:lifts} on this family is exactly transport of
orientations by the given letter permutation, regardless of its
parity.

We call a transitive family of this second kind an oriented family
of fibres. Each such family costs at least $2\BB$ points. Neither
the count nor the identification requires the fibres themselves to
be singletons. This distinction matters when testing equality at
$4\BB$.

\subsection{Constructing witnesses}

Fix an odd $\sigma$. By Proposition~\ref{prop:small}, with $d=s-2$
and $2d=n-5$, choose the prescribed bijections on all small fibres.
For each large support $S$ take one lift $g_S$ of an even completion
on $S$ and use it on every point of $\Omega_S$. These maps together
form a permutation $u$ of $\Omega$, since they have the completion
action on fibre indices.

The following cases give ordered witnesses for $u$.
\begin{itemize}
\item On any two small fibres use Proposition~\ref{prop:small}.
On any two points of one large label use $g_S$ itself.
\item For distinct supports $S,T$ of which at least one is large,
if $|L\setminus(S\cup T)|\ge2$, choose an even completion on the
union. It gives the prescribed fibre images by definition.
Lemma~\ref{lem:adjust} supplies the point images.
\end{itemize}
The only case left has $S,T$ disjoint, both of size $s$. There is
one unused letter. Suppose one of the two fibres, say the one on
$S$, is plain. For a transposition $\tau$ inside $S$, the even
permutation $\sigma\tau$ has the desired effects on both fibres.
On $T$ it agrees with $\sigma$, and on $S$ there is just one fibre
of the specified family at the target. Apply Lemma~\ref{lem:adjust}
again.

It follows that if there is no oriented family, $u$ satisfies
\eqref{eq:witness} on all pairs. By Lemma~\ref{lem:witness} it lies
in $\Gs$. Take any refined fibre with support $S$ inside an original
one with support $R$. We have $R\subseteq S$ by
Lemma~\ref{lem:refine}. The refined target is obtained by an even
completion on $S$ and lies inside an original fibre of label
$\sigma R$. Hence $u$ acts as $\sigma$ on the original labels.
Lemma~\ref{lem:detect} gives a contradiction.

\begin{corollary}\label{cor:odd2}
In odd degree a binary structure as above has at least $2\BB$ points.
When equality holds there is just one oriented family and every
refined fibre is a singleton. In particular $K=1$ and $G$ acts as
$A$ on the oriented layer.
\end{corollary}
\begin{proof}
An oriented family is necessary by the preceding argument, and its
$2\BB$ distinct fibres exhaust the allowed order at equality. Then
$K$ fixes every point, so faithfulness gives $K=1$.
\end{proof}

\subsection{Exchanging disjoint supports}

Assume now that $s$ is odd and that the relations consist of unary
and symmetric binary relations. Suppose that there is only one
oriented family. The only outstanding pair has its two fibres in
this family. Let the corresponding orientations on $S,T$ be
$v,w$. Choose a bijection $f:S\to T$ sending $v$ to $w$, and
define $\rho$ on $L$ to be $f$ on $S$, $f^{-1}$ on $T$, and
the identity on the leftover letter. It is a product of $s$
disjoint transpositions, so is odd.

The even permutation $\sigma\rho$ sends the fibre of $v$ to the
target fibre of $w$ and that of $w$ to the target fibre of $v$.
Here we use that the two fibres belong to the \emph{same} family.
Apply Lemma~\ref{lem:adjust} with the two point targets reversed.
We obtain an unordered witness even if there is more than one
point per fibre. Every singleton has an ordered witness already.
Thus $u$ is an automorphism, and the same contradiction on original
labels applies.

\begin{corollary}\label{cor:odd4}
For $n\equiv3\pmod4$ a graph with the given quotient requires
at least $4\BB$ points. The bound holds also for any family of
symmetric binary relations and vertex colours. At equality the
refined fibres are singletons and the action of $G\simeq A$ is
on two copies of the oriented layer.
\end{corollary}
\begin{proof}
At least two oriented families are necessary. Together they contain
$4\BB$ fibres, proving the lower bound and forcing all stated
conclusions at equality.
\end{proof}

For perspective, the permutation $\rho$ in this argument cannot be
made odd by the same construction if $s$ is even. In fact any two
orientation-preserving identifications, one in each direction, have
the same total sign as the use of mutually inverse bijections.
Their discrepancy on one side is even. The exchange of the two
blocks therefore contributes exactly the sign $(-1)^s$. This is
also the sign that appears when the two factors of the orientation
test in Section~\ref{sec:oddgraph} are interchanged.

\section{Even degree and partitions into halves}\label{sec:evenlow}

Let $n=2s$ and suppose $M\le 2\BB$. For the lower bound it suffices
to treat $M<2\BB$. We will also see which feature of the partition
action is necessary at equality.

Call ordinary supports of size at most $s-3$ small. Ordinary supports
of sizes $s-2,s-1$ and all partition labels are large.
The costs of one point per label in the large orbits are
\[
 \begin{array}{c|ccc}
  \text{label} &s-2&s-1&\text{partition}\\ \hline
  \text{cost}/\BB
       &\dfrac{s(s-1)}{(s+1)(s+2)}&\dfrac{s}{s+1}&\dfrac12 .
 \end{array}
\]
Thus $q_D\le2$ for large ordinary labels, and $q_J\le4$ for
partition labels. When $M<2\BB$ the latter upper bound is three.
Lemma~\ref{lem:blocklift} and Proposition~\ref{prop:ind} apply
to every pair of different labels including a large one. For a
partition and an ordinary support take the partition as $D$ and
use the first alternative of that proposition.

Fix an odd $\sigma$. Use Proposition~\ref{prop:small} on the small
fibres with $d=s-3$. For each large ordinary support $S$ use one
lift of an even completion on $S$ on all points above it. These
choices already satisfy the ordered witness condition on the
ordinary fibres. In fact any two ordinary supports have union of
size at most $2s-2$. This permits an even completion, followed
for distinct labels involving a large one by an independent
adjustment. Within a single large label we use its chosen lift.

\subsection{The residual group over a partition}

Take a partition $J=\{U,U^c\}$ that occurs. By
Lemma~\ref{lem:blocklift}, $P_J$ acts trivially on its refined
fibres. The residual group of possible actions is
\[
                         Q_J=W_J/P_J.
\]
This group has order four. The subgroup preserving both halves
individually has order two modulo $P_J$, with nontrivial coset
$h$ represented by one transposition in each half. Write
$\eta:Q_J\to C_2$ for the homomorphism recording whether the
halves are interchanged.

Here is the distinction between the two parities of $s$. Choose
a fixed product $r$ of $s$ disjoint transpositions exchanging
the halves by inverse bijections. If $s$ is even, $r\in W_J$
and $Q_J$ is generated by two distinct involutions $h,\bar r$.
It is a Klein four-group. If $s$ is odd, $r$ is odd. Take a
transposition $t$ in one half. The even element $rt$ has square
$(rtr)t$, representing $h$. Thus $Q_J$ is cyclic of order four.
In the cyclic case every character to a group of order two kills
$h$.

With at most three fibres a $Q_J$-action has only fixed fibres and
possibly one orbit of length two. For four fibres it could also
have two orbits of length two or one orbit of length four. We will
first deal with the cases having no orbit of length four and at
most one nontrivial character type among the two-element orbits.
A type means the corresponding homomorphism to $C_2$, identifying
the nontrivial element with the exchange of the two fibres.
The case of zero two-element orbits is included.

The action over a single partition determines each transitive
family over all partitions. More precisely, an identification over
$J$ commuting with $W_J$ extends by $A$-transport. An element
taking $J$ to a given $J'$ is unique up to right multiplication by
$W_J$, which proves independence of that choice. We will repeatedly
use this description even when there is more than one point per
fibre.

\subsection{When the character only sees the half}

A family fixed over $J$ has one fibre above every partition. A
family of type $\eta$ has two, identified with the individual
halves. Send $J$ to $\sigma J$ and, on the latter families, each
half to its natural image under $\sigma$. One even map of letters
realizes all these choices above each fixed $J$, since we can correct
parity by a transposition within a half. Take one lift on all points
over $J$. The chosen maps permute all partition fibres.

For two different partitions there is a common cell of size at
least two, where a cell means an intersection of one half from
each partition. A transposition inside it corrects parity while
preserving each half individually. For a partition and an ordinary
support $T$, the complement of $T$ has size at least $s+1$ and
therefore contains two letters in the same half. Correct parity
there. These operations give the required transport of the fibres
in both cases. Use Lemma~\ref{lem:adjust} to realize the point
images. A pair over one partition already has its chosen lift as
witness.

\subsection{The other two characters}

We must now handle a character sending $h$ to the nonidentity
element. As just proved, $s$ is even. Fix an orientation $\lambda$
of $L$. For an orientation $v$ of a half $U$, let $Cv$ be the
unique complementary orientation with
\[
                             v\wedge Cv=\lambda .
\]
Here $\wedge$ means concatenation of representative orders on
disjoint sets. Reversal of either orientation reverses their
concatenation. Interchanging two blocks of lengths $a,b$ has sign
$(-1)^{ab}$, by counting the elementary exchanges. In particular
\begin{equation}\label{eq:comp}
         C^2v=(-1)^s v,\qquad
         \tau Cv=(\sgn\tau)C(\tau v)
                   \quad(\tau\in\Sym(L)).
\end{equation}
The notation $-v$ means the opposite orientation. The second
formula follows by applying $\tau$ to $v\wedge Cv=\lambda$.
We have $C(-v)=-Cv$.

For $\epsilon\in\{1,-1\}$ identify
\begin{equation}\label{eq:identify}
                           v\ \sim\ \epsilon Cv .
\end{equation}
Since $s$ is even this identifies the four oriented halves over
$J$ in two pairs. The two resulting classes form an $A$-equivariant
model of a two-element fibre family. The element $h$ reverses
the label in both models. An even block swap $r$ sends $v$ to
one of $Cv,-Cv$, and its action on the classes changes when
$\epsilon$ changes sign. Thus the models realize the two different
characters nontrivial on $h$. They exhaust them since $Q_J$ is
the Klein four-group.

Assume the two-element orbits all have this one type, for a fixed
$\epsilon$. Identify each of their families with the model
\eqref{eq:identify}. Over every $J$ choose any bijection from its
two classes to the two classes over $\sigma J$, using the same
bijection on all copies. One even permutation taking $J$ to
$\sigma J$ realizes these choices. Indeed both choices are available
by precomposition with $h$, and the families fixed over $J$ are
indifferent to this operation. Choose one lift for all points over
$J$. We now verify that these separate choices on different
partitions admit pair witnesses.

\subsection{A partition against an ordinary support}

If $|T|\le s-2$, both halves have two letters outside $T$.
Correct $\sigma$ to be even by a transposition on one such pair.
If the resulting action on the two classes is wrong, precompose
with a transposition in each half, still off $T$. This realizes
the desired class and leaves the restriction to $T$ unchanged.

If $|T|=s-1$, the partition family already costs at least $\BB$
points, so
\[
        q_T\binom{2s}{s-1}\le\BB,\qquad
                         q_T\le\frac{s+1}{s}<2 .
\]
Thus there is a single point over $T$. It suffices to send $T$
setwise to $\sigma T$. Each half contains two letters with the same
membership in $T$, since each half has at least three letters.
Use these pairs to correct parity and then, if necessary, to realize
$h$. This does preserve $T$ setwise, including in the case when one
half has only one letter outside $T$. Independent adjustment on the
two source fibres completes the witness.

\subsection{Two partition labels}

\begin{lemma}\label{lem:twist}
Let $s$ be even, $s\ge6$, and use the model \eqref{eq:identify}
with the same $\epsilon$ over two different partitions $J,J'$.
The subgroup of $A$ stabilizing each of $J,J'$ induces all four
combinations of permutations of the two classes above them.
\end{lemma}
\begin{proof}
Choose representatives $U,V$ of the two partitions. The table of
cell sizes has the form
\[
       \begin{array}{c|cc}
                 &V&V^c\\ \hline
        U        &a&s-a\\
        U^c      &s-a&a
       \end{array}
       \qquad(1\le a\le s-1).
\]
If every entry is at least two, use one transposition inside
each of two cells in the same row. This permutation is even
within each half of the row partition, and odd within each half
of the column partition. It fixes the first class and reverses
the second. A column gives the other independent exchange.

It remains to consider $a=s-1$, after possibly replacing $V$ by
$V^c$. Write $U\setminus V=\{x\}$, $V\setminus U=\{y\}$ and put
$\tau=(x\,y)$. One transposition in each of the two large diagonal
cells reverses both classes. To obtain an element acting differently
on the two pairs, interchange $U\cap V$ and $U^c\cap V^c$ by
mutually inverse bijections and also interchange $x,y$. Call this
permutation $g$. It is a product of $s$ transpositions and so is
even. It interchanges the halves in each partition, and $g\tau=\tau g$.

Let $v$ orient $U$ and $w$ orient $V$. Write $w=\delta\tau v$
for $\delta=\pm1$. The representatives of the two image classes
on the \emph{original} halves $U,V$ are $\epsilon C(gv)$ and
$\epsilon C(gw)$. The odd sign in \eqref{eq:comp} gives
\[
              \epsilon C(gw)=-\delta\tau\,\epsilon C(gv).
\]
If $\epsilon C(gv)=\alpha v$ then $\epsilon C(gw)=-\alpha w$.
Thus $g$ reverses exactly one class. Along with simultaneous
reversal this proves the assertion.
\end{proof}

For a pair $J,J'$ an even permutation taking both partitions to
their images under $\sigma$ exists by parity correction inside a
common cell. Lemma~\ref{lem:twist} permits precomposition to realize
the chosen bijections on both pairs of classes. In the presence of
fixed families the same element works there automatically. Now use
Lemma~\ref{lem:adjust}. This verifies all required witnesses.

\subsection{Conclusion in even degree}

Whenever the cases treated above apply, the permutation of points
we have constructed lies in $\Gs$. Its effect on original labels
is that of $\sigma$. Indeed for an ordinary refined support use
the inclusion of Lemma~\ref{lem:refine}. For a partition $J$ we
send all refined fibres over it by a single lift of an element
taking $J$ to $\sigma J$, and the only possible original labels
are $J$ and the empty label. This reasoning also applies if the
partition family is absent. It contradicts Lemma~\ref{lem:detect}.

\begin{corollary}\label{cor:evenlow}
For even $n$ one has $b(n)\ge2\BB$. At equality every refined
fibre is a singleton, all labels are partitions, and the action of
$Q_J$ on the four fibres over a partition is faithful. It is either
regular or the disjoint union of two two-element actions given by
distinct nontrivial characters. In particular if $s$ is odd only
the regular case is possible.
\end{corollary}
\begin{proof}
The contradiction applies to every action on at most three fibres
above a partition, and in particular if $M<2\BB$. At equality the
only cases left are one orbit of length four or two orbits of length
two with distinct nontrivial characters. Each requires four fibres,
so by \eqref{eq:cost} they must all be singletons and exhaust the
points. An action of a group of order four on one orbit of length
four is regular. Two different index-two kernels in that group
intersect trivially, proving faithfulness in the other case.
\end{proof}

This also explains why the graph construction for $s$ odd below
uses a cyclic order of length four. A choice of one orientation
pair over each partition would give an action through a quotient
of order at most two, exactly the case just ruled out.

\section{Recognizing oriented subsets by exchanges}\label{sec:exchange}

We turn to the upper bounds. The vertices used in the constructions
will be orientations of sets of size $s$. We will recover the sets
and the letter permutations from adjacency alone. The key is a
signed version of the Johnson graph in which two kinds of triangles
behave differently.

\subsection{The ordinary Johnson graph}

For a set of $n$ letters the Johnson graph $J(n,k)$ has as vertices
the $k$-subsets. An edge replaces one letter by a different one.
The graph distance is
\[
                d(S,T)=k-|S\cap T| .
\]
Indeed an exchange changes the intersection size by at most one,
and successively replacing the letters of $S\setminus T$ by those
of $T\setminus S$ gives a shortest path.

We recall the clique proof of the automorphism theorem. See
Ramras and Donovan \cite{RD} below the middle level, Ganesan
\cite{Gan} at the middle level, and Jones and Jajcay \cite{JJ}
for the surrounding family of merged Johnson graphs. We will need
the effect on individual types of triangles in addition to the
group.

\begin{lemma}\label{lem:john}
Let $2\le k\le n/2$ and $n\ge6$. The maximal cliques of $J(n,k)$
are
\[
 \begin{array}{ll}
 \text{stars} & \{S:R\subset S\},\qquad |R|=k-1,\\
 \text{tops} & \{S:S\subset W\},\qquad |W|=k+1 .
 \end{array}
\]
For $n>2k$ every automorphism is induced by a permutation of
the letters. For $n=2k$ complementation is an additional generator
and interchanges the two types.
\end{lemma}
\begin{proof}
For adjacent $S=R\cup\{x\}$ and $T=R\cup\{y\}$ a common
neighbour containing $R$ is in their star. Any other common
neighbour must omit a letter of $R$, and must then contain both
$x$ and $y$ and all other letters of $R$. Thus it belongs to their
top. A neighbour of the first kind and one of the second are at
distance two, so a clique on the edge lies in one of the two
displayed cliques. Each displayed clique has a third vertex and
cannot be extended.

The sizes are $n-k+1$ and $k+1$. If $n>2k$ the stars are therefore
distinguished. They meet in one vertex precisely when their
indexing $(k-1)$-sets are adjacent in $J(n,k-1)$, and are otherwise
disjoint. A star-preserving automorphism hence acts on the next
lower level. Continuing gives a permutation on the single letters.
At each step a $k$-set is determined by the $(k-1)$-sets it contains,
so the same letter permutation acts at every level.

For $n=2k$, two different tops meet in one vertex precisely when
their indexing sets differ by one exchange. A star and a top meet in two vertices when the indexing $(k-1)$-set
is contained in the indexing $(k+1)$-set, and are disjoint otherwise. Thus the
graph on maximal cliques defined by intersection in one vertex
has exactly two connected components, the stars and the tops.
Connectivity on each side follows from the exchange paths.
An automorphism either preserves the two components or interchanges
them. In the latter case follow it by complementation, reducing
to the former. From the next lower level the strict inequality
$n>2(k-1)$ permits the preceding descent.
\end{proof}

\subsection{The exchange graph}

Take $n=2s$ or $2s+1$, with $s\ge6$. Let $\OO$ consist of the
two orientations of every $s$-set. An orientation $v$ has underlying
set $|v|$ in this section. If $S,T$ are adjacent in $J(n,s)$, write
$\tau_{ST}$ for the transposition of the two letters of their
symmetric difference. The \emph{exchange graph} $E$ joins $v$
over $S$ to $\tau_{ST}v$ over $T$. There is a matching between
the two pairs of orientations. The common reversal
\[
                          F:v\longmapsto -v
\]
and all natural letter permutations preserve the matchings.

One can also describe this graph using incidences of oriented
faces of a simplex. For $R$ of size $s-1$, the orientations above
$R\cup\{x\}$ and $R\cup\{y\}$ are exchanged into each other
precisely when they induce the same orientation of $R$ on deleting
$x$ and $y$, moving the deleted letter to the front in each case.
After choosing one reference orientation on every set, the product
of the two incidence signs records whether the exchange matching
preserves or reverses these references. Changing a reference
interchanges the two vertices over that set. This is the signed
Johnson graph interpretation via boundary matrices, for which
see also Fallat, Gupta, Herman and Parenteau \cite{FGHP}.

\begin{lemma}\label{lem:count}
For adjacent supports $S,T$, two oriented vertices above them
have $n-s-1$ common neighbours in $E$ if adjacent and $s-1$
if nonadjacent. For distinct vertices on the same support the count
is zero. For distance two it is at most four, and for larger distance
it is zero.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:john}, write $S=R\cup\{x\}$ and
$T=R\cup\{y\}$. The common neighbouring supports in the star are
$R\cup\{z\}$ for $z\notin S\cup T$, giving $n-s-1$ choices.
Along each such path of length two the composite sends $x$ to $y$
and fixes $R$, agreeing on $S$ with the direct exchange.
For a fixed orientation over $S$ the orientation at the intermediate
set is forced. The path reaches exactly the oriented neighbour over
$T$.

The other possible intermediate sets are
$(R\setminus\{r\})\cup\{x,y\}$, where $r\in R$. The two moves
send $r$ to $y$ and $x$ to $r$, while the direct exchange would
send $x$ to $y$ and fix $r$. The two identifications of $S$ with
$T$ differ by a transposition. Each of these $s-1$ paths therefore
reaches the opposite orientation.

The two vertices over one set have different neighbours over every
adjacent set, since each exchange is a matching. At distance two,
a common neighbouring support has to receive one of the two letters
missing from the first set and lose one of its two extra letters.
This gives four choices of support and at most one intermediate
orientation over each. The last assertion follows from distance.
\end{proof}

\begin{proposition}\label{prop:exchange}
The full automorphism group of the exchange graph is the natural
$\Sym(L)\times\langle F\rangle$.
\end{proposition}
\begin{proof}
Join two distinct vertices in an auxiliary graph if they have
more than four common neighbours in $E$. Lemma~\ref{lem:count}
identifies this graph with $J(n,s)$ in which each vertex has been
replaced by two nonadjacent vertices having the same open
neighbourhood. We need to verify that no further vertices have
equal open neighbourhoods.

Adjacent vertices of a simple graph have different open
neighbourhoods. If the supports $S,T$ are at distance at least two
and a letter outside their union exists, exchange a letter of
$S\setminus T$ for that outside letter. The result is adjacent
to $S$ but remains at distance at least two from $T$.
If $S\cup T=L$ then $n=2s$ and $T=S^c$. Every neighbour of $S$
has distance $s-1>1$ from $T$. This proves the required distinction.
The equal-neighbourhood classes in the auxiliary graph are exactly
the pairs of orientations on individual sets.

An automorphism of $E$ consequently induces an automorphism of
$J(n,s)$. For $n=2s$ we must rule out a letter permutation followed
by complementation. A triangle of supports in a star carries two
triangles of oriented vertices, because the two-step transport
agrees with the direct exchange. A triangle in a top carries none,
because those transports differ by sign. These statements follow
from the path calculation in Lemma~\ref{lem:count}.
Complementation interchanges stars and tops, so cannot occur.
By Lemma~\ref{lem:john} and the natural action of letters, we can
now reduce to an automorphism fixing every support.

The remaining action on each pair of orientations is either identity
or reversal. Two adjacent supports must have the same choice to
preserve their exchange matching. Connectivity of the Johnson graph
forces a single choice everywhere. This proves the claim, since
the common reversal commutes with all letter permutations and is
not induced by one.
\end{proof}

The counts play two different roles. At $n=2s$ the two possible
counts over adjacent supports agree. This permits recognition of
the underlying supports while leaving the two matchings above an
edge indistinguishable by that count. The triangle calculation is
what removes the extra complementation of the underlying Johnson
graph.

\section{Disjointness tests in odd degree}\label{sec:oddgraph}

Let $n=2s+1$. Fix the total orientation $\lambda$ of $L$. For
disjoint $s$-sets $S,T$ and orientations $v,w$ of these sets let
$p$ be the unique letter outside their union. Define a sign
$\theta(v,w)\in\{1,-1\}$ by
\begin{equation}\label{eq:theta}
                     v\wedge w\wedge p=\theta(v,w)\lambda .
\end{equation}
This is the disjointness test used in \cite[Section 2]{G}.
It satisfies
\begin{align}
        \theta(-v,w)=\theta(v,-w)&=-\theta(v,w),\notag\\
        \theta(w,v)&=(-1)^s\theta(v,w),\label{eq:theta-sign}\\
        \theta(\sigma v,\sigma w)&=(\sgn\sigma)\theta(v,w).\notag
\end{align}
These identities follow from the sign of a permutation of the
concatenated order. We call the condition $\theta=1$ a positive
test. It selects exactly one of the two orientations of $T$ for
a fixed orientation of $S$.

\subsection{A single directed relation}

On $\OO$ take as ordered pairs both directions of every exchange
edge and all positive tests, the latter in the displayed order
of \eqref{eq:theta}. For odd $s$, no test on a given pair holds
in both directions, by \eqref{eq:theta-sign}. The bidirectional
part of the relation is therefore precisely the exchange graph.
Proposition~\ref{prop:exchange} restricts the automorphisms to a
letter permutation followed by an optional common reversal. The
reversal preserves the test, whereas odd permutations interchange
positive and negative tests. Thus the full group is
$A\times\langle F\rangle$.

For even $s$ the relation is symmetric. We show next that it still
determines its two kinds of edges. This gives the graph upper bound
in the class $n\equiv1\pmod4$ and the directed upper bound there
at the same time.

\begin{lemma}\label{lem:triangle}
Suppose $s$ is even, $n=2s+1$ and $s\ge6$. In the union of the
exchange edges and positive tests the edges lying in triangles
are precisely the exchange edges.
\end{lemma}
\begin{proof}
Each exchange edge lies above an edge in a star and is completed
to a triangle above a third member of that star. Three test edges
would require three pairwise disjoint $s$-sets. A single test with
two exchanges is impossible since disjoint sets have Johnson distance
$s>2$.

For two tests with one exchange, fix the vertex $v$ incident
with both tests and put $S=|v|$. The other two supports $T,T'$
are different $s$-subsets of the same $(s+1)$-set $L\setminus S$.
Thus $T'$ is obtained from $T$ by exchanging a letter of $T$ with
the leftover letter $p$. This transposition $\tau$ fixes $v$ and
takes the orientation $w$ above $T$ to the required exchange
neighbour $\tau w$ above $T'$. But
\[
                      \theta(v,\tau w)=-\theta(v,w),
\]
so the two tests cannot both be positive.
\end{proof}

Recognition of $E$ again gives exactly the group
$A\times\langle F\rangle$. This completes the one-layer constructions
for odd $n$.

\subsection{Two copies and an intrinsically recognizable matching}

For odd $s$ use two copies $\OO_0,\OO_1$ of $\OO$. Put exchange
edges in the first copy only. Between copies insert the matching
$(v,0)\sim(v,1)$ and the edges
\[
         (v,0)\sim(w,1)\qquad
              (|v|\cap|w|=\varnothing,\ \theta(v,w)=1).
\]
This is a simple undirected graph. The order of the arguments of
$\theta$ is specified by the two copies.

Each vertex in either copy has one matching neighbour and $s+1$
test neighbours across the two copies, one on each $s$-subset of
the complement. In $\OO_0$ it also has $s(n-s)$ exchange neighbours.
The copies are thus distinguished by degree. The first copy
recovers its supports by Proposition~\ref{prop:exchange} and the
proof of that proposition.

Consider the neighbours in $\OO_0$ of one vertex $(w,1)$.
Their supports are $|w|$ and the $s$-subsets of $L\setminus|w|$.
The latter sets intersect each other, while $|w|$ is disjoint from
every one of them. Disjointness is recognized by Johnson distance
$s$. Thus the matching neighbour is singled out without using any
prior identification of the second copy. The matching forces the
same permutation on both copies. As before the sign test retains
precisely the even permutations of the letters and the common
reversal.

We have obtained $4\BB$ vertices with the required full group when
$n\equiv3\pmod4$. The need for two copies has a direct interpretation.
A test between two copies has an order supplied by the graph
itself. On a single copy an unordered pair admits the exchange
witness of Corollary~\ref{cor:odd4}.

\section{Complementation in even degree}\label{sec:evenupper}

Let $n=2s$. Use the operation $C$ of \eqref{eq:comp} above every
partition into halves, always with the same total orientation
$\lambda$. The identities of that equation hold without any parity
condition on $s$. We distinguish the two cases according to $C^2$.

\subsection{Even half size}

When $s$ is even, $C^2=1$ and $C$ has no fixed point. Put in all
exchange edges on $\OO$ and the matching $\{v,Cv\}$.
Every exchange edge again lies in a triangle. A triangle through
a matching edge would have to use two exchanges because the matching
is disjoint, and that would connect complementary supports by a
path of length two. Thus membership in triangles identifies the
exchange graph.

An automorphism acts by $\sigma\in\Sym(L)$ and an optional $F$.
The reversal $F$ commutes with $C$. Equation~\eqref{eq:comp} shows
that an even $\sigma$ preserves the matching, while an odd one sends
the partner of $v$ to $-C\sigma v$, the wrong orientation of the
complement. Hence this graph on $2\BB$ vertices has full group
$A\times\langle F\rangle$.

\subsection{Odd half size and the graph of partitions}

Suppose $s$ is odd. Then $C^2=F$ and $C$ is a cycle of length four on
the four oriented halves over a partition $J$. The unordered relation
joining $v$ to $Cv$ would also join it to $C^{-1}v$. In view of
\eqref{eq:comp}, that relation is preserved by every odd letter
permutation. We instead use the cyclic order to specify extra edges
\emph{between} partitions.

We need some elementary facts about the folded Johnson graph.
Its vertices are the partitions in $\PP$. Two are adjacent if
one exchange takes a half of the first to a half of the second.
We write $\JJ$ for this graph. It is connected as the projection
of $J(2s,s)$ by complementation. If $J,J'$ are adjacent and one
fixes a half $U$ of $J$, there is exactly one half $V$ of $J'$
at distance one from $U$. Indeed
\begin{equation}\label{eq:dist}
                        d(U,V^c)=s-d(U,V).
\end{equation}
The other choice of $U$ replaces $V$ by its complement, giving
the same transposition $\tau_{UV}$. We denote it by $\tau_{JJ'}$.
There are $s^2$ neighbours of $J$, corresponding to the $s^2$
different exchanges across the halves.

\begin{lemma}\label{lem:commonfold}
For $s\ge6$, two different vertices of $\JJ$ have at most $2s$
common neighbours.
\end{lemma}
\begin{proof}
Fix $U$ over the first partition. Each common neighbour has a unique
representative $T$ at distance one from $U$. Some half $V$ of
the second partition is adjacent to $T$, hence has distance at most
two from $U$. By \eqref{eq:dist} there is at most one such $V$,
independent of the common neighbour. The chosen $T$ identifies its partition, so the common neighbours
inject into the common neighbouring sets of $U,V$ in $J(2s,s)$.
At distance one these number $2s-2$ by the star and top counts,
and at distance two there are four.
\end{proof}

\begin{proposition}\label{prop:fold}
For $s\ge6$ every automorphism of $\JJ$ comes from a unique
permutation of the letters.
\end{proposition}
\begin{proof}
For an $(s-1)$-set $R$ let $\mathcal C_R$ consist of the partitions
one of whose halves contains $R$. We show that these are the maximal
cliques. Given a clique, choose a half $U$ of one of its vertices
and represent the other vertices by their unique halves at distance
one from $U$. Two chosen representatives are at distance at most
two. If they represent different adjacent partitions, their
distance is one or $s-1$ by \eqref{eq:dist}, hence is one.
We have lifted the clique to a clique in the Johnson graph.
It lies in a star or a top by Lemma~\ref{lem:john}. Projection
of a top is the projection of the complementary star. Conversely
a full star projects to a clique, and a larger clique could be
lifted using one member of that star as the starting representative.
All the original members lift back to the same star, contradicting
its maximality.

If $R,R'$ are different $(s-1)$-sets, they can lie in the same
half of a partition only when $|R\cup R'|=s$, in which case that
half is uniquely determined. They can lie in opposite halves only
when disjoint. In that case the two unused letters can be assigned
in either of two ways. Since $s\ge6$, these conditions are mutually
exclusive, and
\[
 |\mathcal C_R\cap\mathcal C_{R'}|=
 \begin{cases}
 1 & |R\cap R'|=s-2,\\
 2 & R\cap R'=\varnothing,\\
 0 & \text{otherwise}.
 \end{cases}
\]
In particular different indexing sets give different cliques,
each of size $s+1$. Their intersection-in-one graph recovers
$J(2s,s-1)$ and hence the letters by Lemma~\ref{lem:john}.
Finally a partition is determined by its incident cliques.
The corresponding $(s-1)$-sets are exactly those contained in
one of its two halves. Two letters are in the same half if and
only if some such set contains them both. This proves uniqueness
as well as existence of the inducing permutation.
\end{proof}

\section{A graph from four cyclically arranged vertices}\label{sec:cyclic}

Here $s$ is odd, $n=2s$ and $s\ge7$. For each $J\in\PP$ the
block $X_J$ consists of the four elements of $\OO$ over $J$.
Use no edges inside these blocks. For each adjacent pair $J,J'$
in $\JJ$, put $\tau=\tau_{JJ'}$. A vertex $v$ over $J$ has exactly
the following neighbours over $J'$:
\begin{equation}\label{eq:cycleedge}
                         \tau v,\qquad C\tau v.
\end{equation}
No edges occur between nonadjacent blocks. Denote the graph by $X$.

For a transposition $\tau$, \eqref{eq:comp} and $C^2=F$ imply
$\tau C=C^{-1}\tau$. Thus both $\tau$ and $C\tau$ are involutions,
so \eqref{eq:cycleedge} is symmetric. They send $v$ to different
vertices because $C$ changes the underlying half. The graph is
simple and has order $4|\PP|=2\BB$. Even permutations commute with
$C$ and transport the exchange transpositions to their conjugates,
so act as automorphisms. The common reversal $F$ also acts.

\subsection{Recovering the blocks and their cycles}

Fix $v\in X_J$. On an edge of $\JJ$ use $v$ as base at $J$
and $\tau v$ at $J'$. Write the four vertices at the two ends as
$C^a v$ and $C^b\tau v$, with $a,b\in\ZZ/4\ZZ$. Then
\eqref{eq:cycleedge} becomes
\begin{equation}\label{eq:cyclecoord}
                         a+b\in\{0,1\}\pmod4 .
\end{equation}
In particular consecutive values of $a$ have exactly one common
neighbour in $X_{J'}$, whereas opposite values have none.
Thus $v$ and $Cv$ have $s^2$ common neighbours in $X$ and $v$
and $-v$ have none. For points over two different blocks,
Lemma~\ref{lem:commonfold} gives at most $2s$ possible common
neighbouring blocks, each contributing at most two common neighbours.
Consequently the auxiliary relation
\[
     v\ne w,\qquad |N_X(v)\cap N_X(w)|>4s
\]
is exactly the disjoint union of the cycles
$v,Cv,C^2v,C^3v$ above the partitions. This uses $s^2>4s$.
The cycles have been recovered as unoriented four-cycles.

Every automorphism $u$ of $X$ therefore permutes the blocks and
induces an automorphism of $\JJ$, as the edges between blocks detect
adjacency in $\JJ$. By Proposition~\ref{prop:fold} this action is
induced by a unique letter permutation $\sigma$.

\subsection{Keeping track of the bases}

Choose $v\in X_J$ and use $\sigma v$ as base of $X_{\sigma J}$.
The induced map of the recovered four-cycles has the form
\begin{equation}\label{eq:affine}
               u(C^a v)=C^{e_J a+t_J(v)}\sigma v,\qquad
             e_J\in\{1,-1\},\quad t_J(v)\in\ZZ/4\ZZ.
\end{equation}
Indeed, the image of the base gives the translation and the image
of its next vertex gives the sign. Although we know the action of
$\sigma$ on the letters, its natural map on the oriented vertices
has not yet been shown to preserve $X$.

If $v$ is replaced by $C^c v$, the base chosen at the image changes
by $C^{(\sgn\sigma)c}$ in view of \eqref{eq:comp}. Substitution
in \eqref{eq:affine} gives
\begin{equation}\label{eq:offset}
          t_J(C^c v)=t_J(v)+(e_J-\sgn\sigma)c\pmod4 .
\end{equation}
It follows that $e_J$ and the parity of $t_J(v)$ are intrinsic to
the block with its image. A full residue modulo four need not yet
be intrinsic. This is the reason to compare parities before trying
to choose bases globally.

For adjacent $J,J'$ use the compatible bases $v,\tau v$ as in
\eqref{eq:cyclecoord}. The bases at the images are compatible too,
since the new exchange transposition is $\sigma\tau\sigma^{-1}$.
Let $t=t_J(v)$ and $t'=t_{J'}(\tau v)$. Formula
\eqref{eq:cyclecoord} for all pairs with $b=-a$ forces
\[
                   (e_J-e_{J'})a+t+t'\in\{0,1\}\pmod4
                             \quad\text{for every }a .
\]
If the two signs differ the left side takes two values differing
by two, which is impossible. By connectivity of $\JJ$ there is a
single sign $e$. Using both allowed sums in \eqref{eq:cyclecoord}
now yields
\begin{equation}\label{eq:shifts}
                       t+t'\equiv
             \begin{cases}
               0 & e=1,\\
               1 & e=-1
             \end{cases}
                          \pmod4 .
\end{equation}
Indeed the two residues $t+t'$ and $t+t'+e$ must form the set
$\{0,1\}$.

If $e=-1$, the intrinsic parities in \eqref{eq:offset} differ
on every edge of $\JJ$. This contradicts the triangles in a
projected star $\mathcal C_R$. We have proved $e=1$ without
assuming any global choice of compatible bases.

\subsection{Recovering the exchange relation}

For $e=1$, equation \eqref{eq:shifts} preserves the sum $a+b$ in
compatible coordinates. In particular edges with $a+b=0$ map to
edges of that same kind. By \eqref{eq:cycleedge} these are exactly
the exchange edges $C^a v\sim \tau C^a v$. Each exchange of a
letter between the two halves corresponds to such an edge between
adjacent partitions. Thus $u$ preserves the entire exchange graph.

Proposition~\ref{prop:exchange} implies that $u$ is a natural
permutation of the letters, possibly followed by $F$. The letter
permutation must be $\sigma$ by the uniqueness in
Proposition~\ref{prop:fold}. In \eqref{eq:affine} the sign of such
a map is $\sgn\sigma$, since $F=C^2$ commutes with $C$. As $e=1$,
the permutation $\sigma$ is even. We have proved
\[
                            \Aut(X)=A\times\langle F\rangle .
\]

\begin{proof}[Proof of Theorem~\ref{th:main}]
In odd degree the lower bounds are Corollaries~\ref{cor:odd2}
and~\ref{cor:odd4}, and the upper constructions are in
Section~\ref{sec:oddgraph}. In even degree Corollary~\ref{cor:evenlow}
applies to both classes. The graphs of Section~\ref{sec:evenupper}
for even $s$ and of the present section for odd $s$ meet that
bound. A symmetric graph relation can be read as a directed relation
using both arcs on every edge. All the exhibited quotients have
kernel generated by $F$.
\end{proof}

\section{Rigidity at equality in odd degree}\label{sec:rigid}

We prove Theorem~\ref{th:eq}. Throughout $n=2s+1$. We have already
determined the refined action. At $2\BB$ in the binary problem it
is a single oriented layer. At $4\BB$ in the graph problem for
$s$ odd it consists of two oriented layers. In both cases $K=1$,
so the chosen $G$ is a copy of $A$ acting by natural transport.
The two tasks left are to show that the original kernel preserves
the supports and to determine its action over each support.

\subsection{Orbital tests on oriented layers}

Use a fixed total orientation $\lambda$ and keep the sign $\theta$
of \eqref{eq:theta}. Call the simultaneous reversal on all copies
$F$. We record several properties of the $A$-orbits on ordered pairs.

\begin{lemma}\label{lem:orientorbit}
The following hold on any disjoint union of copies of the oriented
layer with diagonal action of $A$.
\begin{enumerate}
\item The permutation $F$ lies in the $2$-closure of $A$.
\item If two underlying sets intersect, natural transport by an
odd letter permutation can be imitated on the pair by an element
of $A$.
\item For fixed ordered copy indices, ordered pairs on disjoint
supports form two orbits, distinguished by $\theta$. An odd
letter permutation interchanges them.
\end{enumerate}
\end{lemma}
\begin{proof}
For supports $S,T$ with $|S\cap T|\ge2$, use a transposition in
the intersection and a transposition outside the union. There
are $1+|S\cap T|$ letters outside. The product is even and reverses
both orientations. If $|S\cap T|\le1$, use one transposition in
each of $S\setminus T,T\setminus S$. This proves the first claim.
For an intersecting pair at least two letters are unused, so parity
can be corrected there without changing the pair.

On disjoint supports, choose bijections to any target sets taking
the two given orientations to the target orientations. Mapping the
remaining letter to the remaining letter completes a permutation
of $L$. By \eqref{eq:theta-sign} it is even exactly when the two
test signs agree. Both possibilities occur by reversing just one
orientation.
\end{proof}

In particular $F\in\Gs$ in all equality cases under discussion. Also,
for each point over $S$ its original label is either $S$ or the empty
set by Lemma~\ref{lem:refine}, since the refined point stabilizer
contains $P_S$. The choice between these two possibilities is
constant on each copy by transitivity of $A$. Lemma~\ref{lem:detect}
requires at least one copy to have nonempty original labels.
The action of $F$ preserves the supports and the copy indices.
It therefore fixes all original labels, including any empty ones,
and lies in $\Ks$ by that lemma.

\subsection{The one-layer case}

Suppose the binary minimum is attained on one layer. Every point
over $S$ has original label $S$. Hence $\Ks$ acts within the pairs
of orientations over each $S$. There must be some named relation
distinguishing the two disjoint-support orbits of
Lemma~\ref{lem:orientorbit}. Otherwise every odd letter permutation
would preserve all relations. It would preserve unary relations by
transitivity and binary relations by that lemma. On the original
labels it would act as the odd permutation, contradicting
Lemma~\ref{lem:detect}.

For disjoint supports a kernel element must thus reverse both
orientation pairs or neither. The disjointness graph on $s$-sets
is connected. Indeed two sets differing by one exchange have the
complement of their union as a common disjoint $s$-set. Every
Johnson path can therefore be replaced by a walk using disjointness.
It follows that the only possible kernel actions are $1,F$.
Both occur, and $\Gs=\Ks G$ is the product of $A$ and
$\langle F\rangle$, with the desired action and projection.
This proves the one-layer assertion including the graph case
$s$ even.

\subsection{Crossing between the two copies}

Suppose now that $s$ is odd and a graph of minimum order $4\BB$ is
given. Denote its two copies by $X_0,X_1$. For disjoint supports
within a copy the adjacency value is constant, say $a_i\in\{0,1\}$
on $X_i$. Indeed transposing the ordered pair interchanges the two
signs by \eqref{eq:theta-sign}, and adjacency is symmetric. Between
copies there must be a sign $\zeta\in\{1,-1\}$ such that for
disjoint supports
\begin{equation}\label{eq:cross}
           (v,0)\sim(w,1)\quad\Longleftrightarrow\quad
                          \theta(v,w)=\zeta .
\end{equation}
Otherwise an odd letter permutation preserving both copies would
preserve all adjacencies, by Lemma~\ref{lem:orientorbit}. As
there is a copy with nonempty original labels, the effect on the
original labels contradicts Lemma~\ref{lem:detect}.

We need a separate argument to exclude the possibility that the
other copy is supported by a single original fibre of empty label.
This is important because the group $G$ selected by minimality need
not be normal in $\Gs$.

\begin{lemma}\label{lem:noempty}
In the two-copy graph at equality all points over $S$ have original
label $S$.
\end{lemma}
\begin{proof}
Suppose exactly one copy, say $X_0$, has nonempty labels.
Renumbering the copies may change $\zeta$ and does not affect the
argument. The distinction of labels makes both copies invariant under
$\Ks$. On $X_0$ the group $\Ks$ acts within the pairs over the
individual sets, so its image there is an elementary abelian
$2$-group. On $X_1$ the group $\Ks$ is transitive. Indeed the
original fibre of any point of $X_1$ has empty support, hence
is $A$-invariant as a fibre, and contains the entire $G$-orbit
of that point.

For each $y\in X_1$ form its neighbourhood $D_y\subseteq X_0$.
The collection of distinct such subsets is a transitive set for
the image of $\Ks$ on $X_0$, since $D_{ky}=kD_y$.
Its cardinality $r$ is a power of two. Also $r$ divides $2\BB$,
because all fibres of the map $y\mapsto D_y$ have the same size
by transitivity. Writing $\nu_2$ for the exponent of two in an
integer, the factorial formula gives
\[
 \nu_2(\BB)=\sum_{j\ge1}
   \left(\left\lfloor\frac{n}{2^j}\right\rfloor
       -\left\lfloor\frac{s}{2^j}\right\rfloor
       -\left\lfloor\frac{s+1}{2^j}\right\rfloor\right)
       \ \le\ \lfloor\log_2 n\rfloor .
\]
Each term is zero or one by $n=s+(s+1)$, and the formula follows
by counting multiples of the powers of two in each factorial.
Thus $r\le2n$.

On the other hand $D_y$ is stabilized in $A$ by $P_S$ if $y$
lies over $S$. It is neither empty nor the whole of $X_0$, since
\eqref{eq:cross} distinguishes the orientations of any set disjoint
from $S$. An element of $A$ stabilizing $D_y$ and sending $S$ to
a different $s$-set $T$ would force its stabilizer to contain both
$P_S$ and $P_T$. These generate $A$ by Lemma~\ref{lem:gen}, since
$T^c$ meets $S$ and $S^c$. This would make $D_y$ invariant under
a transitive group on $X_0$, impossible. Hence its stabilizer is
contained in $A_{\{S\}}$, giving at least $\BB$ translates $D_{gy}$
for $g\in G$. This contradicts $r\le2n$ for large $n$.
\end{proof}

We can now study the kernel as a group of permutations within
each four-point set above an $s$-set. Denote the four-point set
by $Y_S$. A priori a kernel element could interchange the two copies
on some supports. The restriction to a single adjacency relation
will rule this out.

\subsection{The kernel on four vertices over each set}

Let $\mathcal D$ be the graph on the $s$-sets with adjacency given
by disjointness. We saw above that it is connected. It also has
an odd closed walk. In cyclic order on the $2s+1$ letters, take
intervals of length $s$ whose starting points successively advance
by $s$. Successive intervals are disjoint and after $2s+1$ steps
one returns to the initial interval. The starting points are all
distinct because $\gcd(s,2s+1)=1$.

First suppose $a_0\ne a_1$. For disjoint $S,T$ the degrees from
a vertex in $Y_S$ to $Y_T$ are $2a_i+1$ according to the copy
$i$. The two degrees distinguish the copies, so a member of $\Ks$
acts by an orientation change $f_i(S)\in\{1,-1\}$ on each pair
$(S,i)$. By \eqref{eq:cross},
\[
             f_0(S)=f_1(T),\qquad f_1(S)=f_0(T)
                       \qquad(S\cap T=\varnothing).
\]
Following an odd closed walk gives $f_0(S)=f_1(S)$ at its starting
point, and connectivity propagates a single value everywhere.
Thus $\Ks=\langle F\rangle$.

Suppose next $a_0=a_1$. Take the complement of the graph if
necessary, so both are zero. This changes the selected sign
$\zeta$ when taking the complement, and leaves the automorphism
group unchanged. For each $S$ choose a reference orientation $v_S$.
Use coordinates in $\ZZ/4\ZZ$ on $Y_S$ in the order
\begin{equation}\label{eq:four}
       (v_S,0),\quad(v_S,1),\quad(-v_S,0),\quad(-v_S,1).
\end{equation}
Changing the reference adds two to all four coordinates. For a
disjoint ordered pair $S,T$, \eqref{eq:cross} and the antisymmetry
of $\theta$ say that the edges between $Y_S$ and $Y_T$ form the
matching
\begin{equation}\label{eq:translate}
        a\longmapsto a+\delta_{ST},\qquad
                   \delta_{ST}=\zeta\,\theta(v_S,v_T)\in\{1,-1\}.
\end{equation}
For example if $\theta(v_S,v_T)=\zeta$, the vertex of coordinate
zero goes to coordinate one. The vertex of coordinate one belongs
to the second copy, so reversing the order of the test changes its
sign and gives coordinate two as partner. Reversal by $F$ supplies
the other two edges. The opposite sign gives the inverse translation.

\begin{lemma}\label{lem:kernelrot}
Under these hypotheses each $k\in\Ks$ acts by adding the same
residue modulo four on every $Y_S$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:noempty}, $k$ induces a permutation $k_S$ of
the coordinates in each $Y_S$. Across any disjointness edge,
$k_T$ is conjugate to $k_S$ by the translation in
\eqref{eq:translate}, since the matching is preserved. Around
an odd closed walk the composite translation adds an odd number,
so is a four-cycle. The permutation $k_S$ at the start must commute
with this cycle. A permutation commuting with a four-cycle is a
power of it, since its value at one point determines all the others.
It follows that $k_S$ is a translation. All translations commute,
so propagation along the connected graph $\mathcal D$ gives the
same translation on every support.
\end{proof}

\begin{lemma}\label{lem:noquart}
The simultaneous translation by one in \eqref{eq:four} does not
belong to $\Ks$.
\end{lemma}
\begin{proof}
Assume it does. For $S\cap T\ne\varnothing$, including $S=T$,
write $M_{ST}(a,b)$ for adjacency of the corresponding points in
$Y_S,Y_T$. We have
\[
                         M_{ST}(a,b)=m_{ST}(b-a)
\]
for some function $m_{ST}$ by simultaneous translation. We claim
that $m_{ST}(d)=m_{ST}(-d)$.

For $S=T$ this is symmetry of adjacency. For different $S,T$
choose a bijection $S\setminus T\to T\setminus S$ and its inverse
for the reverse map, fixing the intersection and all unused letters.
It is an involution interchanging the supports. If necessary correct
its parity by transposing two letters outside the union, possible
since the sets meet. The resulting involution belongs to $A$ and
interchanges $v_S,v_T$ up to the same sign in the two directions.
Indeed if $v_S$ goes to $\alpha v_T$ then $v_T$ goes to
$\alpha v_S$ by the square of the permutation. In the coordinates
\eqref{eq:four} the map interchanges the two supports with a common
shift $c$ of zero or two. Consequently
\[
          M_{ST}(a,b)=M_{TS}(a+c,b+c)=M_{ST}(b+c,a+c),
\]
proving the claim.

Let $R$ be the permutation $a\mapsto-a$ on every $Y_S$.
It is independent of the choice between the two reference
orientations. It preserves all adjacencies and nonadjacencies
on pairs with intersecting supports, by the claim. Natural transport
by a fixed odd permutation $\sigma$ also preserves these pairs
by Lemma~\ref{lem:orientorbit}. On a disjoint pair the reflection
$R$ preserves the copy indices and reverses the orientations in
just the second copy. Thus on cross-copy pairs it changes the
sign of $\theta$, as does $\sigma$. Within a copy the disjoint
pairs remain nonedges. It follows that $\sigma R$ is an
automorphism of the whole graph. It acts on the original labels
by $\sigma$ in view of Lemma~\ref{lem:noempty}, contradicting
Lemma~\ref{lem:detect}.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:eq}]
A subgroup of the translations of $\ZZ/4\ZZ$ containing the
translation by two but not the translation by one is precisely
the group of order two. Lemmas~\ref{lem:kernelrot}
and~\ref{lem:noquart} therefore give $\Ks=\langle F\rangle$ also
when $a_0=a_1$. In every case $\Gs=\Ks G$, the intersection of the
two factors is trivial, and $G$ acts by natural even transport
commuting with $F$. The original quotient sends the element of $G$
representing $a$ to $a$ and kills $F$, as claimed.
\end{proof}

The argument at $4\BB$ used that a graph supplies one symmetric
adjacency matrix. The lower bound for a family of symmetric relations
in Corollary~\ref{cor:odd4} did not require this restriction.

\section{Rigidity for graphs with odd half size}\label{sec:evenrigid}

There is a further consequence of the equality information in
Corollary~\ref{cor:evenlow}. For graph minima in degree
$n\equiv2\pmod4$ one can recover the necessity of the two consecutive
residues in \eqref{eq:cyclecoord}, without any assumption on the
adjacencies inside a block or between distant blocks.

\begin{theorem}\label{th:evenrigid}
Let $n=2s$ be sufficiently large with $s$ odd. For every graph
of order $2\BB$ whose full group maps onto $A$, the full group
with its quotient acts as $A\times\langle F\rangle$ on the oriented
$s$-sets. For two adjacent partitions, in the compatible coordinates
of Section~\ref{sec:cyclic} the edges are given by
\[
                         a+b\in\{j,j+1\}\pmod4
\]
for one fixed residue $j$.
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:evenlow} the refined fibres are singleton
points and $Q_J$ acts regularly on the four over $J$. Thus $K=1$
and $G$ acts as $A$. The action on the oriented halves is another
copy of the same action. Indeed $P_J$ fixes the four oriented halves
above $J$ and the quotient $Q_J$ acts transitively, by the double
transposition and a block swap. An equivariant identification of
the two regular actions over $J$ extends by $A$-transport to every
partition. Use that identification. Since $A$ is transitive on
the points, all original labels must have the same type. By
Lemmas~\ref{lem:refine} and~\ref{lem:detect} every original label
above $J$ is $J$. Thus $\Ks$ preserves each block $X_J$ setwise.

As $C$ commutes with $A$, the regular action over $J$ is by rotations
of $v,Cv,C^2v,C^3v$. Any permutation commuting with the four-cycle
is a rotation. In particular the graph inside a block depends only
on differences of coordinates, with opposite differences equivalent
by symmetry. Natural transport by an arbitrary letter permutation,
and also $C$, preserve adjacency within the blocks. To see that the
same rule holds in every block, use transitivity on partitions
by even permutations and the commutation with $C$.

Consider now two distinct nonadjacent partitions. Every cell of
their intersection table has size at least two. Products of two
transpositions in a row or a column allow the two orientations to
be reversed independently while preserving the chosen halves.
Consequently adjacency for this pair of blocks depends only on the
two underlying halves. An odd letter permutation can be corrected
to even by a transposition in any one cell, preserving the desired
half images. Also, there is an even permutation interchanging both
pairs of halves simultaneously. Interchange opposite cells of
equal sizes by bijections and adjust parity within a cell. This
shows that simultaneous application of $C$ preserves these
adjacencies as well.

For adjacent partitions fix compatible bases $v,\tau v$, where
$\tau$ is the exchange transposition. Consider a map $g\in A$
of the ordered pair of partitions to another such pair with bases
$w,\tau' w$. If $gv=C^c w$, then
\[
                       g\tau v=\tau'gv=C^{-c}\tau' w .
\]
Thus $g$ sends $(a,b)$ to $(a+c,b-c)$ and preserves the sum.
The group $A$ is transitive on ordered adjacent pairs of partitions,
as is seen by matching the four cells and correcting parity within
a large cell. Furthermore the common stabilizer of the two partitions
can interchange both pairs of halves, by matching opposite cells
and again correcting parity. Such an element has odd shift $c$
on the first block, since $C$ changes the underlying half. Its
powers give every shift. Thus the four possible sums are exactly
the orbits on ordered vertex pairs over adjacent partitions. The sum
is independent of the compatible bases, whose changes shift the two
coordinates by opposite amounts. Reversal of the ordered pair also
preserves the sum. There is therefore a single $D\subseteq\ZZ/4\ZZ$
selecting the adjacency sums over all these pairs.

Natural transport by an odd permutation acts on these sums by
$d\mapsto-d$, and applying $C$ simultaneously adds two. If $D$
were invariant under either $d\mapsto-d$ or $d\mapsto2-d$, then
an odd letter permutation, alone or followed by $C$, would preserve
adjacency everywhere by the preceding cases. Since $C$ leaves
each partition invariant as a label, the induced action on original
labels would be odd. This contradicts Lemma~\ref{lem:detect}.
The first reflection interchanges $1,3$ and the second interchanges
$0,2$. We must therefore select one odd and one even residue,
that is, two consecutive residues as asserted.

In particular $F=C^2$ preserves the graph and belongs to $\Ks$.
Let $k\in\Ks$. The edges between adjacent blocks give an
eight-cycle, since for each $a$ the two neighbours have coordinates
$j-a,j+1-a$, and consecutive values of $a$ have just one
common neighbour in the other block. Thus the intrinsic four-cycle
on each block is preserved by $k$, because $k$ already preserves
the individual blocks. Write its action in each block as
$a\mapsto e_J a+t_J$ with $e_J=\pm1$. Over an adjacent pair the
same variation of $a$ at fixed sum as in \eqref{eq:shifts} shows
that $e_J=e_{J'}$. The common sign is global by connectivity.
For compatible bases the necessary offsets satisfy
\[
                  t_J+t_{J'}=
          \begin{cases}
             0 & e=1,\\
             2j+1 & e=-1
          \end{cases}
                         \quad\text{in }\ZZ/4\ZZ .
\]
The negative case would give a two-colouring by the intrinsic
parities as in \eqref{eq:offset}, impossible on a triangle.
In the positive case $k$ fixes the partition labels and the offsets
are independent of the bases. Along every edge they are negatives
of each other. A triangle gives $2t_J=0$, and connectivity then
forces the same choice of zero or two throughout. Hence
$\Ks=\langle F\rangle$. As in odd degree, $\Gs=\Ks G$ is the
claimed direct product with its natural projection.
\end{proof}

This argument used symmetry of adjacency inside a four-point block.
An ordered relation there could distinguish a step of $C$ from
a step of $C^{-1}$. The theorem makes no assertion about the full
group of an arbitrary binary minimizer in even degree.

\section{The two possible graph actions in degree divisible by four}\label{sec:split}

Suppose now $n=2s$ with $s$ even. The equality alternatives from
Corollary~\ref{cor:evenlow} have different consequences. In this
section we complete the determination of the full groups at the
graph minimum. We also distinguish the permutation representations
that can occur.

Write $Z_+$ and $Z_-$ for the two sets obtained by
\eqref{eq:identify}, using $\epsilon=1,-1$, respectively, over
all partitions. Each has two points above every partition. On their
disjoint union let $F$ reverse the represented orientation in both
sets. This is well defined because $C$ commutes with reversal.
Recall that $A$ acts on each of $Z_+,Z_-$ and that a natural odd
letter permutation interchanges them by \eqref{eq:comp}.

\begin{theorem}\label{th:split}
If $n\equiv0\pmod4$ is sufficiently large, every graph minimizer
has full group $A\times\langle F\rangle$ with the specified
quotient. There are precisely two possibilities for the action up
to permutation isomorphism, and both occur.
\begin{enumerate}
\item the single oriented layer $\OO$,
\item the union $Z_+\sqcup Z_-$.
\end{enumerate}
\end{theorem}

In the proof we use the graph $\JJ$ of adjacent partitions from
Section~\ref{sec:evenupper}, which was defined independently of
the parity of $s$. For any different partitions $J,J'$ consider
the table of intersections of their halves. Its two complementary
cell sizes will be denoted by $a,s-a$. We first record the full
range of motions that act on a pair of partitions.

\subsection{Comparing the actions over two partitions}

Use the Klein four-group
\[
                   V=\{1,F,C,FC\}
\]
on the oriented halves over one partition. Here $F$ and $C$
commute and both have square one. The group $W_J$ induces exactly
$V$ on the four points over $J$. Its action commutes with $V$
by \eqref{eq:comp}, and it is transitive, since a double
transposition reverses the orientation and an even block exchange
changes the half. The centralizer of a regular abelian group is that
group itself. Indeed a commuting permutation is determined by the
image of any chosen base point and a translation realizes every
choice. This identifies $Q_J$ with $V$, independently of the base
orientation.

Under the identification there are three nontrivial characters,
which we write multiplicatively with values in $\{1,-1\}$:
\[
 \begin{array}{c|rr|l}
              &F&C&\text{two-point action}\\ \hline
 \eta         & 1&-1&\text{individual halves}\\
 \chi_+       &-1& 1&Z_+\\
 \chi_-       &-1&-1&Z_-
 \end{array}
\]
For an odd relabelling, the corresponding change of coordinates
in $V$ is the automorphism
\[
                  \phi(F)=F,\qquad \phi(C)=FC ,
\]
so $\phi^2=1$. It fixes $\eta$ under pullback and interchanges
$\chi_+$ and $\chi_-$.

\begin{lemma}\label{lem:pairactions}
For distinct partitions $J,J'$, the image of $W_J\cap W_{J'}$
in $V\times V$ is as follows.
\begin{enumerate}
\item If the partitions are nonadjacent, the image consists of
all pairs $(v,w)$ with $\eta(v)=\eta(w)$, except that for
$a=s/2$ the image is all of $V\times V$.
\item If they are adjacent, the image is
$\{(v,\phi(v)):v\in V\}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For nonadjacent partitions all four cell sizes are at least two.
One transposition in each cell of a row, or one in each cell of
a column, realizes the independent flips $(F,1),(1,F)$.
Simultaneous exchange of both pairs of halves is always possible
by matching opposite cells and correcting parity in a cell. This
gives all pairs with equal half-exchange character. Interchanging
the halves of just one of the partitions requires equality of all
four cell sizes. When they are equal, match cells by that
interchange and correct parity inside one cell again.

For adjacent partitions the two small cells are singletons and
their union is intrinsic to the pair. An element stabilizing both
partitions preserves this two-element set and therefore commutes
with the exchange transposition $\tau=\tau_{JJ'}$. If the element
acts by $v$ over the first partition, its action on the second
is $\tau v\tau^{-1}=\phi(v)$ by \eqref{eq:comp}. All first
coordinates occur. The product of two transpositions in the two
large cells, one in each, gives $F$ there. Simultaneous exchange
of both pairs of halves gives one of $C,FC$. These generate $V$.
\end{proof}

Ordered pairs of partitions with the same unordered list of sizes
$\{a,s-a\}$ form one $A$-orbit. To see this, match representatives
so the tables coincide, transport the cells by arbitrary bijections
and correct parity in a large target cell. A similar argument works
on a single partition. We use this observation to compare rules
on different pairs of blocks.

\subsection{Regular action over a partition}

Suppose first the action of $Q_J$ is regular. Then $G\simeq A$
acts on $\OO$, by the same transport argument as in the proof
of Theorem~\ref{th:evenrigid}. All original labels are the
corresponding partitions, by transitivity and
Lemma~\ref{lem:detect}. The permutation $F$ belongs to $\Ks$.
Indeed within one block simultaneous reversal is in $V$, and
on any two different blocks $(F,F)$ occurs by
Lemma~\ref{lem:pairactions}. Thus $F$ has pair witnesses and
fixes the labels.

Consider adjacent partitions. Fix an oriented half $u$ above $J$
and the compatible base $\tau u$ above $J'$, where $\tau=\tau_{JJ'}$.
Use coordinates $v,w\in V$ for the vertices $vu,w\tau u$. By
Lemma~\ref{lem:pairactions} the quantity
\[
                            d=w\phi(v)^{-1}
\]
parametrizes the orbits on these ordered pairs. This parameter
is independent of the compatible bases, since replacing $u$ by
$zu$ changes $\tau u$ to $\phi(z)\tau u$. The rule is the same
on all ordered adjacent partition pairs by even transport.
Reversing the two endpoints changes $d$ to $\phi(d)^{-1}=\phi(d)$.
Write $f(d)$ for adjacency. Symmetry therefore implies
\begin{equation}\label{eq:f}
                                f(C)=f(FC).
\end{equation}

We claim $f(1)\ne f(F)$. Otherwise \eqref{eq:f} makes adjacency
between adjacent partitions independent of orientations once the
two underlying halves have been specified. The same independence
holds for nonadjacent partitions by the independent flips in
Lemma~\ref{lem:pairactions}. Thus between distinct blocks any odd
letter permutation preserves the resulting relation on halves.
For each pair one may correct parity within a common cell, since at
least one cell has size two or more. Within each individual block
choose an even lift of the required transport of its two halves,
by correcting the fixed odd permutation inside one half. Applying
these choices separately on the blocks gives an automorphism acting
oddly on original labels, impossible by Lemma~\ref{lem:detect}.

Consequently the bipartite graph between adjacent blocks is either
a matching or the complement of a matching in the complete bipartite
graph. The matching is $u\mapsto \tau u$ or $u\mapsto F\tau u$,
with the same choice everywhere, as follows by taking the unique
value in $\{1,F\}$ where $f$ differs from $f(C)$. Any element of
$\Ks$ preserves the blocks and hence these matchings. Its action
at the end of a walk of adjacent partitions is conjugate to its
action at the start by the composite of the matchings.

Fix $J=\{U,U^c\}$ and take a triangle of $s$-sets based at $U$
through a common $(s-1)$-set. Its three projected partitions are
distinct. For the ordinary exchange matchings the composite around
this triangle fixes the two orientations on $U$ and exchanges those
on $U^c$. Indeed, writing the sets as $R\cup\{x\}$,
$R\cup\{y\}$, $R\cup\{z\}$, the composite transposition product
$(z\,x)(y\,z)(x\,y)$ fixes $U$ pointwise and interchanges $y,z$.
Taking a triangle based at $U^c$ interchanges the roles of the two
halves. With matchings $F\tau$ the two resulting permutations are
interchanged, since the length is three and $F$ commutes with
letter permutations.

The kernel action on the block over $J$ must commute with each
of these two transpositions. It therefore preserves the pair over
each individual half. The permitted choices there are identity
and reversal. Transportation along the matchings forces the same
choice on any two $s$-sets differing by one exchange, for the matching
takes one orientation pair onto the other. Connectivity of
$J(2s,s)$ now gives just $1,F$ in $\Ks$. This proves the first
alternative of Theorem~\ref{th:split} for the regular case.

\subsection{Two distinct characters}

We are left with two two-point actions of different types over a
partition. Recall that all refined fibres at equality are singletons
by Corollary~\ref{cor:evenlow}. Thus $K=1$ and $G\simeq A$ also
in this case. Each local $Q_J$-orbit gives one global $G$-orbit,
of size $2|\PP|=\BB$. Indeed two points over $J$ are in the same
global orbit precisely when they are related by the stabilizer
$W_J$. An identification with a chosen two-point model over $J$
extends uniquely by transport to this global orbit. Two choices of
an element taking $J$ to the same partition differ on the right
by an element of $W_J$, whose action is respected by the initial
identification. Thus the only choices are the initial identifications
on the two local orbits.
For the pair $\eta,\chi_\epsilon$, the two characters can be
prescribed independently on one partition. They can also be
prescribed independently on distinct partitions, by
Lemma~\ref{lem:pairactions}. For nonadjacent partitions use the
independent reversal on the $\chi_\epsilon$ side and a simultaneous
exchange of halves. For adjacent partitions use the distinct
characters $\eta$ and $\chi_\epsilon\circ\phi$ on $V$.
Thus within a block and between any two blocks all adjacencies
between these two types are independent of the individual points.

This rules out the pair $\eta,\chi_\epsilon$. In fact we can apply
an odd $\sigma$ by natural transport on the individual halves,
and choose arbitrary bijections over $\sigma$ on the
$\chi_\epsilon$ pairs. On two halves of type $\eta$ there is an
even witness by parity correction within a common cell or, in one
block, inside a half. For the $\chi_\epsilon$ type use
Lemma~\ref{lem:twist} on distinct blocks and a stabilizer element
on one block. On a mixed pair the independence just proved suffices,
since an even map of the underlying partitions exists. This gives
an automorphism. At least one orbit has nonempty original labels.
On each orbit the original label over $J$ is uniformly $J$ or
uniformly empty, by transitivity. The proposed map acts by $\sigma$
on original labels, a contradiction.

The remaining pair is $\chi_+,\chi_-$. Identify the orbits with
$Z_+,Z_-$. By Lemma~\ref{lem:pairactions}, for points of the same
type on different blocks the two signs can be changed independently.
This includes adjacent blocks, because pulling $\chi_\epsilon$
back by $\phi$ gives $\chi_{-\epsilon}$. For different types
the signs can be changed independently on one block and on two
nonadjacent blocks. For different types on adjacent blocks, the
two signs are coupled. In this last case there is a natural
matching
\begin{equation}\label{eq:zm}
       [u]_\epsilon\longmapsto[\tau_{JJ'}u]_{-\epsilon}.
\end{equation}
It is well defined because the transposition is odd.
The matching and its opposite are the two orbits on such pairs
at fixed blocks under their common stabilizer, since simultaneous
reversal is available. The rule on reversing the blocks and the
types is the inverse matching, as $\tau_{JJ'}^2=1$.

Adjacency must select precisely one of these two matchings on
cross-type pairs at adjacent partitions. Otherwise it selects all
or none there. In that case arbitrary bijections on sign pairs above
an odd relabelling, preserving each type, preserve all edges by
the preceding independence and the transitivity on ordered pairs
of partitions with the given table of cell sizes. They preserve
the internal edge or nonedge of each sign pair as well. The same
contradiction on original labels results.

Both types have nonempty original labels. To verify this, suppose
one has empty labels. Then $\Ks$ acts transitively on the points
of that type and within individual two-point sets on the other
type. Form the neighbourhoods of points of the former type in
the latter. The number of distinct neighbourhoods is a power of
two dividing $\BB$, hence at most $n$, by the factorial count
in Lemma~\ref{lem:noempty}, now with $n=2s$. Each such neighbourhood
is nonempty and proper by the selected matching on adjacent blocks.
For a point over $J$ it is stabilized in $A$ by $P_J$. Any element
of its stabilizer taking $J$ to $J'\ne J$ would force invariance
under $P_J$ and $P_{J'}$, which generate $A$ by Lemma~\ref{lem:gen}.
This is impossible by transitivity on the other type. There are
therefore at least $\BB/2$ distinct translates, a contradiction.

It remains to show that the kernel cannot mix the two types.
For a point of either type over $J$, count its neighbours in the
four-point block over $J'$, allowing $J'=J$. The contribution
from the opposite type is the same for the two types. Indeed it
is either zero or two when unconstrained by a matching, since
interchanging the ordered blocks by an even permutation and using
symmetry leaves this value unchanged. In the matching case it
is one. The same-type contribution for different blocks is either
zero or two, while for $J'=J$ it is zero or one.

If these same-type counts agreed for the two types for all pairs
of blocks, natural transport by an odd permutation interchanging
$Z_+$ and $Z_-$ would be an automorphism. Within each type this
follows from the counts and the independence of signs on distinct
blocks. For cross-type pairs it follows from independence where
available, and for the matchings from the identity
$\sigma\tau_{JJ'}\sigma^{-1}=\tau_{\sigma J,\sigma J'}$.
This transport preserves either selection of the matching or its
opposite. Its effect on original labels is impossible. So some
counts differ. The difference distinguishes the types for elements
fixing all the blocks, and by transitivity the distinction is
available over every $J$.

The kernel thus acts by flips on the sign pairs. The chosen
matchings tie the flips on $(J,+)$ to those on $(J',-)$ for
adjacent $J,J'$, and likewise with signs interchanged. The graph
on these signed block indices is connected, since $\JJ$ is connected
and has a triangle. Indeed a walk in $\JJ$ changes type at every
step, and its parity can be changed by a detour to a triangle and
back. It follows that only simultaneous reversal is possible.
It preserves all the described relations and fixes the original
labels, so $\Ks=\langle F\rangle$ in this case also.

\subsection{Realizing the two-type action}

The graph in Section~\ref{sec:evenupper} realizes the first
alternative. To realize the second, take the vertices $Z_+\sqcup Z_-$.
Join the two vertices of $Z_+$ over every partition. Between types
use the matching \eqref{eq:zm} on all ordered adjacent pairs of
partitions, with the positive type on the first partition.
Use no other edges. The action of $A$ and the simultaneous reversal
$F$ preserve these edges.

The degrees on $Z_+,Z_-$ are $s^2+1,s^2$, respectively, so
the two types are intrinsic. The internal edges on $Z_+$ give its
pairs over the partitions. For each vertex of $Z_-$ consider the set
of positive pairs that it meets by adjacency. These are exactly
the neighbours in $\JJ$ of its underlying partition. The two
negative vertices over the same partition have the same such set.
Distinct partitions have different neighbourhoods, since their
degree is $s^2$ and by Lemma~\ref{lem:commonfold} they have at
most $2s$ common neighbours. This recovers the two systems of
pairs, but we must still align their induced permutations.

Let $p$ and $q$ be the permutations on the positive and negative
pairs induced by an automorphism. They preserve the bipartite
incidence relation given by adjacency in $\JJ$. Two distinct
positive pairs have as common incident negative pairs the common
neighbours of their underlying partitions. If the partitions are
adjacent the count is $2s-2$, whereas for distinct nonadjacent
partitions it is at most four. To check exactness in the adjacent
case, fix adjacent representatives $U,V$. Every common neighbouring
set of $U,V$ projects to a common neighbouring partition, and
these projections are distinct by the unique representative at
distance one from $U$. Lemma~\ref{lem:commonfold} supplies the
reverse inclusion. Thus $p$ preserves adjacency in $\JJ$.
Since $q$ acts on the other side of its incidence relation,
$pJ$ and $qJ$ have the same neighbourhood for every $J$, forcing
$p=q$. Proposition~\ref{prop:fold} gives a common inducing letter
permutation $\sigma$.

We show that $\sigma$ must be even. Start at a half $U$ of a
partition $J$. List the $s$ transpositions exchanging it with
$U^c$ by a fixed bijection and its inverse. Apply them successively.
On partitions this gives a walk of length $s$ from $J$ back to
$J$. In the bipartite incidence relation, starting on the positive
side ends on the positive side, since $s$ is even. The composite
of the edge matchings along this walk is the action on the two
positive vertices above $J$ of the product $g$ of these
transpositions. This follows directly from \eqref{eq:zm}.
The even permutation $g$ interchanges the halves. Hence its
actions on the two positive and on the two negative vertices are
opposite in the sense that one is identity and the other a swap,
by the character table above.

Along the image walk the transpositions are the conjugates by
$\sigma$ of those in the original walk. Its composite matching
on the positive pair is therefore induced by $\sigma g\sigma^{-1}$.
If $\sigma$ were odd, this action would be equivalent to the
\emph{negative} action of $g$, since odd letter transport interchanges
the two models. But a graph automorphism conjugates the two
composite matchings on the positive pairs. An identity and a swap
cannot be conjugate. This excludes odd $\sigma$.

After composing with natural even transport we are reduced to
an automorphism fixing every pair in both types. Connectivity of
the bipartite incidence graph forces its flips to be simultaneous
as before. Thus the constructed graph has full group
$A\times\langle F\rangle$. Its action has two orbits, whereas
the single-layer action is transitive, so the actions are
inequivalent. This finishes the proof of Theorem~\ref{th:split}.

\begin{corollary}\label{cor:allgroups}
For every sufficiently large degree, any simple graph attaining
$m(n)$ with a specified epimorphism to $A_n$ has full group
$A_n\times C_2$ and kernel of order two.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:eq} in odd degree,
Theorem~\ref{th:evenrigid} in degree $2$ modulo four and
Theorem~\ref{th:split} in degree zero modulo four.
\end{proof}

\section{Odd kernels and a missing size}\label{sec:oddker}

We now return to arbitrary $n$, with $s=\lfloor n/2\rfloor$.
Assume
\begin{equation}\label{eq:oddhyp}
                 M<2^{n-2},\qquad |\Ks|\ \text{odd}.
\end{equation}
We will derive a contradiction for every binary structure admitting
the quotient. The argument above the central binomial scale must
allow a growing number of fibres on a label. We avoid classifying
the possible actions on them. Instead, a first application of
the witness method forces the simultaneous odd permutations in
the two blocks of a large label to fix every fibre there. A second
application will then construct the forbidden odd relabelling of
the letters.

\subsection{Choosing a separating size}

\begin{lemma}\label{lem:gap}
There is an integer $k$ with
\[
                  s-\lfloor2\sqrt n\rfloor\le k\le s-3
\]
such that no refined fibre has ordinary support of size $k$.
If ordinary labels of size less than $k$ are called small and
all other occurring labels large, then for some absolute constant
$C_0$
\[
                     q_D\le C_0\sqrt n
\]
for every large refined label $D$. Both blocks of such a label
have size at least $s-\lfloor2\sqrt n\rfloor$.
\end{lemma}
\begin{proof}
Let $Z$ have the binomial law with parameters $n,1/2$, so
$\mathbb EZ=n/2$ and $\operatorname{Var} Z=n/4$. The probability
of $|Z-n/2|\ge2\sqrt n$ is at most $1/16$ by Chebyshev's inequality.
By symmetry the probability on the lower side of the mean inside
this window is at least $15/32-O(1/\sqrt n)$, allowing for a
possible middle atom. Removing the last few terms to stop at $s-3$
costs $O(1/\sqrt n)$, because the largest atom is $\BB/2^n$.
The integer lower endpoint $s-\lfloor2\sqrt n\rfloor$ includes
all the remaining lower-side terms in the window. Therefore
\[
           \sum_{a=s-\lfloor2\sqrt n\rfloor}^{s-3}\binom na
                     > 2^{n-2}
\]
for large $n$. If every such size occurred among the refined
supports, the cost of one point per support alone would exceed
\eqref{eq:oddhyp}. This proves the first assertion.

For $0\le j\le 2\sqrt n$, the ratio to the central term is
\[
         \frac{\binom n{s-j}}{\binom ns}
           =\prod_{t=0}^{j-1}\frac{s-t}{n-s+t+1}.
\]
Each factor is at least $1-10/\sqrt n$ for large $n$. Indeed the
denominator exceeds the numerator by $n-2s+2t+1\le4\sqrt n+2$
and is at least $n/2$. The product is bounded below uniformly
by a positive constant, since $\log(1-x)\ge-2x$ for
$0\le x\le1/2$. The orbit length for every large ordinary label
is thus at least a fixed positive multiple of $\BB$, and the
orbit length for partitions is $\BB/2$. Now use \eqref{eq:cost},
\eqref{eq:oddhyp} and the asymptotic estimate for $\BB$.
The block-size assertion follows from the choice of $k$.
\end{proof}

From now on fix this $k$. Ordinary large labels have size at least
$k+1$. Their complements are larger still. When partitions occur
both halves have size $s$. In particular for any small support $T$
and either block $U$ of a large label we have
\begin{equation}\label{eq:room}
                     |U\setminus T|\ge2 .
\end{equation}
The missing size is used precisely to gain these two available
letters in \emph{both} blocks. Choosing adjacent small and large
sizes without a gap might leave just one available letter in one
of the blocks.

For large $n$ the bound on $q_D$ in Lemma~\ref{lem:gap} is smaller
than either block. Thus Lemma~\ref{lem:blocklift} applies for each
large $D$. In particular the two alternating factors of $P_D$
fix the refined fibres over $D$. If a pair of distinct labels
includes a large one, Proposition~\ref{prop:ind} applies. For two
large labels their unordered divisions are different since the
smaller block identifies an ordinary support, and a partition has
equal blocks. For a large and a small label use \eqref{eq:room}.
We have consequently retained the full independent correction
property in this wider range of orders.

\subsection{A simultaneous reversal on the large labels}

For each large label $D$ take one transposition in each block
and let $r_D\in A$ be their product. The induced permutation
of refined fibres over $D$ is independent of both choices, since
changing the transpositions changes the product by an element of
$P_D$. This permutation has square one. Choose a single lift
$g_D\in G$ of $r_D$ and define
\begin{equation}\label{eq:reversal}
       u(x)=
       \begin{cases}
          g_D x & x\in\Omega_D,\ D\text{ large},\\
          x & x\text{ on a small fibre}.
       \end{cases}
\end{equation}
It is a bijection, since each chosen lift preserves its own
$\Omega_D$. Its square on the points need not be the identity.
Its induced permutation on the refined fibres has square one.

\begin{lemma}\label{lem:match}
For any two different large labels $D,E$ one can choose two
transpositions whose product represents the respective fibre actions
of $r_D$ and $r_E$ at once.
\end{lemma}
\begin{proof}
Form the two-by-two table of block intersections. Mark the cells
containing at least two letters. Every row and every column has
a marked cell, since its sum is at least four. The marked cells
contain a diagonal or an antidiagonal. Indeed if the first row
has a single marked cell, the other column must have a marked
cell in the second row. If both cells of the first row are marked,
use any marked cell of the second row and its opposite. One
transposition inside each selected cell gives one in each block
of both labels, and hence the prescribed fibre actions.
\end{proof}

\begin{proposition}\label{prop:reversal}
The permutation $u$ of \eqref{eq:reversal} belongs to $\Ks$.
Consequently the subgroup of $A$ preserving both blocks of any
large label individually fixes every refined fibre above that label.
\end{proposition}
\begin{proof}
We first give ordered witnesses for $u$. On small fibres take the
identity and within one large label take $g_D$. For a large label
against a small support $T$, choose both transpositions of $r_D$
off $T$, possible by \eqref{eq:room}. Their product fixes $T$
pointwise and acts on the large fibre as required. For two different
large labels use Lemma~\ref{lem:match}. In both mixed cases use
Lemma~\ref{lem:adjust} to specify the two point images. Thus
$u\in\Gs$ by Lemma~\ref{lem:witness}.

We next determine its action on the original labels. For a refined
fibre above a large ordinary $S$, the containing original fibre
has label $S$ or the empty set by Lemma~\ref{lem:refine}, using
the action of $P_S$. For a partition $J$ the analogous options are
$J$ and the empty set. In either case $g_D$ fixes the original
label, and points on small fibres are fixed. This proves that
$u$ fixes all original labels. By Lemma~\ref{lem:detect} it lies
in $\Ks$.

The order of $u$ is therefore odd. By construction it permutes
the refined fibres, and the induced permutation has order dividing
two. Hence it fixes every refined fibre. We do not need the whole
of $\Ks$ to preserve the refined fibre system. The cyclic group
generated by $u$ does so, which is sufficient.

It follows that $r_D$ fixes every refined fibre above $D$. The
subgroup preserving the two blocks individually consists of
permutations even on both or odd on both. It is generated by $P_D$
and $r_D$. This proves the second assertion.
\end{proof}

\subsection{An odd relabelling after reversal}

Let $\sigma\in\Sym(L)$ be odd. On the small fibres use
Proposition~\ref{prop:small} with $d=k-1$. It is applicable since
$2(k-1)\le 2s-8\le n-5$. For each large $D$ choose a single
transposition $\tau_D$ in one of its blocks. Lift the even
permutation $\sigma\tau_D$ to $G$ and use this lift on all points
over $D$. Call the resulting permutation $w$.

To see that the choices fit together, first observe that the lift
sends $\Omega_D$ onto $\Omega_{\sigma D}$. Thus these maps give a
bijection on the large part compatible as a permutation of points
with the already specified small part. Also the action on each
refined fibre index over $D$ is independent of the choice of
$\tau_D$, including the choice of block. Two choices differ by an
even permutation preserving both blocks individually. That subgroup
fixes all the refined fibres there by Proposition~\ref{prop:reversal}.

On a pair from one large label use the chosen lift. On two different
large labels use a common cell of size at least two, taking a single
transposition there to correct the parity of $\sigma$ for both
labels. Against a small support $T$ choose the transposition
off $T$ in either block of the large label. This gives an even
completion on $T$ and thus the correct image of its fibre.
Each of these choices on different labels is followed by the
independent point correction. The small-small witnesses are already
supplied by Proposition~\ref{prop:small}. Lemma~\ref{lem:witness}
now gives $w\in\Gs$.

For large refined fibres the possible original labels are again the
same label and the empty label. The correction $\tau_D$ preserves
both options. For small supports the original support is a subset
by Lemma~\ref{lem:refine}, and a completion on the refined support
maps this subset by $\sigma$. Hence $w$ acts as $\sigma$ on all
original labels. Lemma~\ref{lem:detect} gives the desired
contradiction. This proves the lower bound in Theorem~\ref{th:odd}.

\subsection{An involution on refined fibres}

The construction of $u$ isolates where odd order entered. It also
gives a useful statement without any assumption on the kernel's
order.

\begin{corollary}\label{cor:evendetect}
Suppose $M<2^{n-2}$ and $\Gs$ is the full automorphism group of a
binary structure admitting the quotient $A$. For every choice of
minimal $G$ as above, and every separating size $k$ from
Lemma~\ref{lem:gap}, some element of $\Ks$ preserves the refined
fibre system and acts on it as a nonidentity involution. It fixes
the small refined fibres pointwise. Its action on every large label
at the level of refined fibres is the action of the double
transposition $r_D$.
\end{corollary}
\begin{proof}
All steps through the proof that $u\in\Ks$ in
Proposition~\ref{prop:reversal} were independent of $|\Ks|$.
If the resulting action on refined fibres were trivial, the
subgroup preserving the two blocks individually would fix each
refined fibre above every large label. The construction of $w$
would again contradict Lemma~\ref{lem:detect}. Thus $u$ has exactly
the asserted action.
\end{proof}

The conclusion concerns the action on fibres. An element of even
order inducing an involution need not itself be an involution, and
its involutory power might act trivially on the fibres. This
distinction is why the preceding proof works with the order of
the induced action.

\section{An upper bound with trivial kernel}\label{sec:trivial}

We finish Theorem~\ref{th:odd} by giving a graph with full group
$A$ and $2^{n+1}+O(n^2)$ vertices. The sharp bounds for prescribed
full alternating group in some residue classes are stronger, as
discussed in Section~\ref{sec:main}. The construction below suffices
uniformly across the classes and shows how the extra sign can be
removed by retaining successive subset sizes.

\subsection{Deletion of one letter}

For every $r$ with $2\le r\le n-1$, use both orientations of each
$r$-subset of $L$. For an orientation $v$ on $U$ and $x\in U$ with
$|U|\ge3$, define its deletion $\partial_x v$ by
\begin{equation}\label{eq:delete}
                         x\wedge\partial_x v=v .
\end{equation}
There is a unique choice of the two orientations on $U\setminus\{x\}$
satisfying this equality. In an ordered representative, if $x$ is
in position $j$, indexed from one, deletion without any other
change has to be multiplied by $(-1)^{j-1}$. Thus the definition
is independent of the representative and
\[
           \partial_x(-v)=-\partial_x v,\qquad
           \partial_{\tau x}(\tau v)=\tau(\partial_x v).
\]
These formulas follow directly by concatenating with the first
letter in \eqref{eq:delete}.

Use two copies $L_0,L_1$ of the letter set with different vertex
colours. Give the oriented sets of each size their own colour,
with the top size divided into two colours as described below.
Put in the following edges.
\begin{enumerate}
\item Match the two letter copies by identity. Join each oriented
set to the members of its underlying set in $L_0$.
\item An oriented pair is an ordered pair of distinct letters.
Join it also to its first letter in $L_1$.
\item Join each oriented $r$-set for $r\ge3$ to the $r$ oriented
$(r-1)$-sets $\partial_x v$ obtained from it.
\end{enumerate}
Fix $\lambda$ as before. For $|U|=n-1$ let $y$ be the missing
letter. The last colour is split according as $v\wedge y$ is
$\lambda$ or $-\lambda$.

\begin{proposition}\label{prop:col}
The colour-preserving automorphism group of this graph is the
natural copy of $A$.
\end{proposition}
\begin{proof}
An automorphism induces a permutation $\tau$ of $L_0$ and the same
permutation on $L_1$ by the identity matching. Each oriented set
has its underlying set determined by its neighbours in $L_0$.
For an ordered pair the neighbour in $L_1$ determines which order
occurs. Assume the action on oriented $(r-1)$-sets is natural.
The lower neighbours of $v$ prescribe the orientation of each
deletion. For any one missing letter $x$ within the set there is
exactly one such neighbour on $U\setminus\{x\}$, and reversing
$v$ reverses that neighbour. Equation~\eqref{eq:delete} therefore
determines the action on $v$ uniquely as $\tau v$. This proves
natural transport on every layer. At the top, preserving the two
colours forces $\tau$ even. Conversely every even permutation
preserves all the specified incidences and the final colour split.
\end{proof}

\subsection{Removing the colours}

There are $O(n)$ nonempty colours. Number them from $1$ to $c$.
Add one new vertex $z_i$ for colour $i$, adjacent to every vertex
of this colour. Attach to $z_i$ a path of length $i$ with all its
other vertices new and with no further incident edges. Use distinct
new vertices for the paths. Forget all colours.

The graph on the original vertices and the $z_i$ has minimum degree
at least two. Indeed each original vertex has its colour neighbour
and at least one of the original incidences, and every colour contains
at least two vertices. Repeated removal of all vertices of degree
at most one therefore recovers exactly that graph. All the new paths
are removed and none of the vertices of this core can be removed.
The roots $z_i$ are the vertices of the core with neighbours outside
it. Each is uniquely identified by the length of its attached path.
Fixing the root also fixes the path pointwise. Thus the remaining
adjacencies of $z_i$ recover the colour classes, and every
colour-preserving automorphism extends uniquely. By
Proposition~\ref{prop:col} the full group is $A$.

The number of original vertices is
\[
             2n+2\sum_{r=2}^{n-1}\binom nr=2^{n+1}-4 .
\]
The extra vertices number $c+c(c+1)/2=O(n^2)$. This completes
the proof of Theorem~\ref{th:odd}.

\section{Further questions}\label{sec:questions}

The two bounds of Theorem~\ref{th:odd} leave a factor of eight in
the leading constants. It would be interesting to know whether odd
kernels can improve on the prescribed-full-group lower bound
$2^n-n-2$ from the work of Liebeck. The gap argument uses the
unaffected stabilizer theorem below $2^{n-2}$. Above that threshold
the existence of a nontrivial original label and the pointwise
lifting step both require attention.

For the exact minima, a second question concerns stability.
In odd degree the proof shows that close to the minimum the required
oriented families still consume almost all points. More precisely,
let $M=(2+o(1))\BB$ for binary structures in odd degree, or
$M=(4+o(1))\BB$ for graphs in degree $3$ modulo four.
The refined action has, respectively, one or two transitive
families of singleton oriented fibres occupying all but $o(\BB)$
points for sufficiently large degrees. Indeed the number of points
above either large size is still at most four, since
$\binom{2s+1}{s-1}/\BB\to1$. The witnesses of
Section~\ref{sec:oddlow} still force the respective numbers of
oriented families. The size of a fibre is constant on a transitive
family, so any additional point per fibre in one of those families
would already cost $2\BB$ extra points. The argument does not
describe which small additional orbits can occur or how they
can change the full kernel.

Finally, Corollary~\ref{cor:evenlow} describes the minimal
surjecting subgroup at binary equality in even degree. The graph
arguments determining the full group use the symmetry of the
edge relation. Determining all the full groups for the ordered
binary problem in that degree is a separate question.

\subsection*{Disclosure}
This manuscript is primarily AI-generated. OpenAI Codex assisted
with mathematical arguments, literature searches, drafting and
review. No formal verification or independent peer review is claimed.


\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{5pt plus 1pt minus 1pt}

\bibitem{AD}
M. Anderson and A. Dawar.
On symmetric circuits and fixed-point logics.
\arx{1401.1125}.

\bibitem{GI}
L. Babai.
Graph isomorphism in quasipolynomial time.
\arx{1512.03547}, especially Section~8.3.

\bibitem{Bab}
L. Babai.
Asymmetric coloring of locally finite graphs and profinite
permutation groups: Tucker's conjecture confirmed.
\arx{2110.08492v2}, Section~16.

\bibitem{BSZ}
K. Bauer, D. Sen and P. Zvengrowski.
A generalized Goursat lemma.
\arx{1109.0024}.

\bibitem{BRR}
F. Brenti, V. Reiner and Y. Roichman.
Alternating subgroups of Coxeter groups.
\arx{math/0702177}.

\bibitem{DO}
V. Dalmau and J. Opr\v{s}al.
Local consistency as a reduction between constraint satisfaction
problems.
\arx{2301.05084}.

\bibitem{Del}
D. Deligeorgaki.
Smallest graphs with given automorphism group.
\arx{2108.10384}.

\bibitem{DM}
J. D. Dixon and B. Mortimer.
\href{https://doi.org/10.1007/978-1-4612-0731-3}{\emph{Permutation Groups}}.
Graduate Texts in Mathematics 163, Springer, 1996.

\bibitem{FGHP}
S. Fallat, H. Gupta, A. Herman and J. Parenteau.
Minimum number of distinct eigenvalues of distance-regular and
signed Johnson graphs.
\arx{2411.00250}.

\bibitem{Frucht}
R. Frucht.
\href{https://www.numdam.org/item/CM_1939__6__239_0.pdf}{Herstellung
von Graphen mit vorgegebener abstrakter Gruppe}.
\emph{Compositio Math.} \textbf{6} (1939), 239--250.

\bibitem{Gan}
A. Ganesan.
On the automorphism group of a Johnson graph.
\arx{1412.5055}.

\bibitem{G}
D. Ganz.
Alternating quotients of graph automorphism groups.
\href{https://hexagonmath.org/pdf/2612.09928v1}{Hexagon 2612.09928v1},
2026.

\bibitem{GK}
M. Grech and A. Kisielewicz.
Abelian permutation groups with graphical representations.
\arx{1910.11816}.

\bibitem{GL}
R. M. Guralnick and M. W. Liebeck.
Permutation representations of nonsplit extensions involving
alternating groups.
\arx{1710.10838}.

\bibitem{HLM}
Z. Halasi, M. W. Liebeck and A. Mar\'oti.
Base sizes of primitive groups: bounds with explicit constants.
\arx{1802.06972}.

\bibitem{JJ}
G. A. Jones and R. Jajcay.
Cayley properties of merged Johnson graphs.
\arx{1509.03125}.

\bibitem{Lie}
M. W. Liebeck.
\href{https://doi.org/10.1112/plms/s3-47.2.337}{On graphs whose full
automorphism group is an alternative group or a finite classical group}.
\emph{Proc. London Math. Soc.} (3) \textbf{47} (1983), 337--362.

\bibitem{OP}
O. V. Ogievetsky and L. Poulain d'Andecy.
Alternating subgroups of Coxeter groups and their spinor extensions.
\emph{J. Pure Appl. Algebra} \textbf{217} (2013), 2198--2211.
\arx{1112.6347}.

\bibitem{PSV}
I. Ponomarenko, S. V. Skresanov and A. V. Vasil'ev.
Closures of permutation groups with restricted nonabelian
composition factors.
\emph{Bull. Math. Sci.} \textbf{15} (2025), 2550012.
\arx{2406.03780}.

\bibitem{PVsub}
I. Ponomarenko and A. Vasil'ev.
Two-closure of supersolvable permutation group in polynomial time.
\emph{Comput. Complexity} \textbf{29} (2020), article 5.
\arx{1912.10217}.

\bibitem{PV}
I. Ponomarenko and A. V. Vasil'ev.
Computing the closure of a permutation group.
\arx{2612.38479}.

\bibitem{RD}
M. Ramras and E. Donovan.
\href{https://doi.org/10.1137/090765596}{The automorphism group
of a Johnson graph}.
\emph{SIAM J. Discrete Math.} \textbf{25} (2011), 267--270.

\end{thebibliography}
\endgroup
\end{document}